\documentclass[10pt]{article}
\pdfoutput=1
\usepackage{amsmath,mathtools}
\usepackage[charter]{mathdesign}
\usepackage{microtype}
\let\mathbb\undefined
\usepackage{bbold}
\DeclareSymbolFont{usualmathcal}{OMS}{cmsy}{m}{n}
\DeclareSymbolFontAlphabet{\mathcal}{usualmathcal}
\usepackage{tikz-cd}
\usepackage{booktabs,longtable,array}
\usepackage[shortlabels]{enumitem}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{
 colorlinks=true,
 linkcolor=red!50!black,
 citecolor=green!50!black,
 urlcolor=blue!80!black,
 bookmarksnumbered=true,
 pdftitle={Acyclic Networks: Causal Comparisons, Convex Minors, and Gauge Descent},
 pdfauthor={Zhenyu Sun},
 pdfsubject={Mathematical research manuscript},
 pdfkeywords={acyclic category, causal network, convex minor, natural transformation, gauge groupoid, descent}
}
\usepackage{bookmark}
\usepackage[nottoc]{tocbibind}
\usepackage{geometry}
\usepackage[amsmath,amsthm,thmmarks,hyperref]{ntheorem}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
{
\theoremsymbol{\mbox{\footnotesize $\square$}}
\newtheorem{definition}[theorem]{Definition}
}
{
\theoremsymbol{\mbox{\footnotesize $\heartsuit$}}
\newtheorem{example}[theorem]{Example}
}
{
\theoremsymbol{\mbox{\footnotesize $\diamondsuit$}}
\newtheorem{remark}[theorem]{Remark}
}

\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\newtheorem*{mainC}{Theorem C}
\newtheorem*{mainD}{Theorem D}
\qedsymbol{\mbox{\footnotesize $\square$}}
\usepackage{etoolbox}
\AtEndEnvironment{proof}{\qed}
\numberwithin{equation}{section}

\newcommand{\GL}{\mathrm{GL}}

\newcommand{\Fq}{\mathbb{F}_q}

\title{Acyclic Networks:\\
Causal Comparisons, Convex Minors, and Gauge Descent}
\author{Zhenyu Sun}
\date{\vspace{-5ex}}

\begin{document}
\maketitle
\vspace{1cm}
\begin{abstract}
We study natural transformations, minors, and symmetric monoidal
decorations of finite directed acyclic networks.  For any weakly connected
small source category, a natural transformation into a free acyclic path
category is determined by one component.  If more than one transformation
exists, common prefixes and suffixes give a canonical factorization through
two constant functors and identify the transformation set with a single
set of directed paths.  Consequences include boundary rigidity, a decision
algorithm, and a fundamental-group obstruction to non-uniqueness.
For fusion--embedding minors, right fillings exist exactly when the graph
pushout is acyclic.  A support invariant detects a nonexact minor under
the full gauge congruence, while path-convex embeddings admit two-sided
fillings.  Inverse-image pullbacks give canonical partial-map normal forms,
a scanning algorithm, and a coherent presentation of the cartesian quotient.
For open networks, wire splicing gives units, and diagram groupoids satisfy
descent by homotopy pullback over the interface groupoid, including
through-wires.  This descent is invariant under strong symmetric monoidal
equivalence and compatible with admissible event contractions within each
piece.  Finite-field examples yield orbit classifications, stabilizer
weights, and boundary convolution formulas.  Roof-refinement spaces
realize spheres whose higher homotopy is lost under groupoid completion.
\end{abstract}

\newpage
\tableofcontents
\newpage
\section{Introduction and main results}\label{sec:introduction}

A finite directed acyclic network has a free path category recording its
directed compositions.  Natural transformations compare functors between
such categories, while quotients and embeddings describe changes to the
network itself.  Decorating wires by objects and events by morphisms in a
symmetric monoidal category adds a further question: how do diagram
groupoids behave when networks are glued along an interface?  We classify
non-unique comparisons, identify obstructions to two-sided minor normal
forms, and prove a descent law for these diagram groupoids.

Write $\mathrm P(G)$ for the free path category of a finite directed
acyclic multigraph $G$.  The category $\mathsf{Cau}$ has these graphs as
objects and path functors as morphisms.  A fusion is a graph homomorphism
surjective on vertices and edges; an embedding identifies a graph with a
subgraph.  An embedding is path-convex when every ambient directed path
between its vertices lies in that subgraph.  Formal minors have forward
embeddings and backward quotients.  Sections~\ref{sec:comparisons}--\ref{gau:section} give the definitions and
proofs of the following results.

\begin{mainA}[Classification of causal comparisons]
Let $C$ be a nonempty weakly connected small category, let $H$ be a finite
acyclic graph, and let $F,F':C\to\mathrm P(H)$.
Every component evaluation is injective on $\operatorname{Nat}(F,F')$.
If this set contains at least two elements, there are canonical natural
transformations
\[
 p:F\Rightarrow\Delta d,\qquad q:\Delta c\Rightarrow F'
\]
for vertices $d,c$ of $H$, inducing a bijection
\[
 \mathrm P(H)(d,c)\ \xrightarrow{\ \cong\ }\
 \operatorname{Nat}(F,F'),\qquad
 w\longmapsto q\circ\Delta(w)\circ p.
\]
Consequently both classifying-space maps $BF$ and $BF'$ are null-homotopic
whenever comparisons are non-unique.  If either induced fundamental-group
map is nontrivial, there is at most one comparison.
\end{mainA}

The injectivity part is a special case of a categorical characterization:
evaluation on every weakly connected source is faithful exactly when
every target arrow is both monic and epic
(Theorem~\ref{cmp:evaluation}).  The constant-factorization assertion uses
the free path structure (Theorem~\ref{cmp:factorization}); a product of
two free acyclic categories shows that cancellation alone does not imply it.
For a finite causal-net source, if each component contains a marked
vertex and comparisons are identities there, the comparison category is
a finite poset.  A spanning forest algorithm decides the existence of a
comparison between two given functors by prefix and suffix cancellation.

\begin{mainB}[Minor obstruction and convex repair]
Let $A\xleftarrow{q}H\xhookrightarrow{i}C$ be a fusion--embedding corner.
It admits a fusion--embedding right filling if and only if the pushout
$A\sqcup_H C$ in finite directed multigraphs is acyclic.  There is a
fusion minor from the directed path of length two to the directed path
of length three which has no sub--quotient representative, even under
the full seven-operation gauge congruence.

For path-convex embeddings, both left and right fillings always exist.
Thus $(\mathsf{FU},\mathsf{Emb}_{\mathrm{cvx}})$ is balanced and every
minor for this pair has both a quotient--sub and a sub--quotient normal
form.
\end{mainB}

The right-filling criterion is Theorem~\ref{min:right-filling-criterion}.
The nonexact minor is detected by a two-edge support invariant
(Theorem~\ref{min:nonexact-fusion}), which controls arbitrary sequences of
gauge operations.  Convexity excludes the ambient path excursions that
could create a cycle in the pushout
(Theorem~\ref{min:convex-balanced}).

\begin{mainC}[Canonical normalization and presentations]
Pullbacks of arbitrary causal-net functors along graph embeddings are
inverse-image subgraphs.  For coarse-grainings or fusions, using these
pullbacks gives a canonical roof
$A\xleftarrow{\nu_T}D_T\hookrightarrow B$ for every formal minor $T$,
unique up to its unique apex isomorphism among cartesian normal forms
with fixed endpoint maps.  The cartesian word quotient is
the corresponding category of partial maps in the reverse direction.
Allowing all commutative fillings, while retaining nontrivial
automorphism factors and identity endpoint maps in word isomorphisms,
gives the category of connected components of roof-refinement posets.
The full gauge congruence is a further quotient by automorphism-erasure
relations at every intermediate object.

For a word of $n\geq1$ coarse-graining--embedding factors with intermediate
graphs of size at most $M\geq1$, a right-to-left scan computes the canonical
roof in $O(nM)$ elementary table operations.  Contextual moves with
Peiffer interchange define a free strict $(2,1)$-category; explicit
normalization relations give a coherent presentation of the cartesian
quotient.
\end{mainC}

The cartesian normal form, complexity bound, and quotient comparisons are
proved in Theorems~\ref{norm:canonical-normal-form},
\ref{norm:linear-scan}, and~\ref{norm:quotient-comparison}.  The
two-dimensional construction and its normalization relations are given
in Theorem~\ref{norm:free-track-category}
and Proposition~\ref{norm:cartesian-coherence}.  Canonical-roof uniqueness
belongs to the cartesian quotient; general fillings and automorphism
erasure impose the additional identifications stated in Theorem C.

\begin{mainD}[Open composition and gauge descent]
Let $\mathcal S$ be a small symmetric monoidal category.  Acyclic port
networks compose by splicing interface wires, with event-free identity
networks.  For $G:A\to B$ and $H:B\to C$, let
$\mathcal D_{\mathcal S}(G)$ be the groupoid of diagrams and all edge
isomorphisms satisfying the vertex equations, and put
$\mathcal B_{\mathcal S}(B)=(\mathcal S^{\simeq})^B$.  Cutting the interface
induces an equivalence
\[
 \mathcal D_{\mathcal S}(H\circ_B G)
 \ \simeq\
 \mathcal D_{\mathcal S}(G)
 \times^h_{\mathcal B_{\mathcal S}(B)}
 \mathcal D_{\mathcal S}(H).
\]
These equivalences respect external boundaries, iterated composition,
and disjoint union.  They are invariant under strong symmetric monoidal
equivalences of coefficient categories.  Evaluation of admissible event
blocks defines contraction functors; contractions performed within the
two pieces are compatible with this descent law.
\end{mainD}

The port model and its units are constructed in
Theorem~\ref{open:monoidal-category}; the descent and contraction
statements are Theorems~\ref{gau:descent} and~\ref{eval:descent}.
The boundary analysis also identifies the cartesian morphisms of the
leaf-open category and gives an acyclicity criterion for gluing along
arbitrary injective vertex interfaces.

\subsection{Context and scope}

Lu's causal-net category and its quotient--embedding calculus
\cite{Lu2023} supply the combinatorial setting.  The path-functor
comparison theory developed here uses pointwise category theory
\cite{MacLane1998}, word cancellation, and the graph interpretation of
free-category classifying spaces \cite{Citterio2001}.  The factorization theorem identifies each transformation set containing at
least two elements with a single target path set.
The support invariant and the pushout criterion locate an obstruction in
the unrestricted fusion calculus, while convex embeddings give a stable
class with two-sided normalization.

Partial-map categories are studied in~\cite{CockettLack2002}.
Here the inverse-image model separates
canonical normalization from refinement and from automorphism erasure.
The higher presentation gives interchange equations and a possibly
infinite family of normalization relations.  Critical-branching methods
in higher-dimensional rewriting provide a way to seek finite homotopy bases
\cite{GuiraudMalbos2012}.

The open-network model is compatible with the graphical calculus of
symmetric monoidal categories \cite{JoyalStreet1991} and with the
study of open graphs \cite{DixonKissinger2013}.  Structured and decorated
cospans provide general approaches to compositional systems
\cite{Fong2015,BaezCourser2020,BaezCourserVasilakopoulou2022}.
The edge-isomorphism gauge relation is already present in causal-network
condensation \cite{LuTang2022}.  We retain the gauge transformations as groupoid morphisms and prove
the interface equivalence, its boundary transport, and its compatibility
with event evaluation.  These results produce symmetric monoidal span
semantics and explicit finite-groupoid convolution weights
\cite{BaezHoffnungWalker2010}.

Section~\ref{ex:section} computes the finite-field gauge orbits and
stabilizers of a state--costate network, including the homotopy-fiber
weights of scalar contraction.  It also realizes the standard
$\operatorname{Hom}(K_2,K_n)$ spheres \cite{BabsonKozlov2006} as
roof-refinement spaces.  These examples distinguish gauge isotropy from
the higher topology of refinement.  Section~\ref{sec:further} formulates
the remaining higher-homotopy and semantic-extension questions.

\subsection{Conventions}

All graphs are finite directed multigraphs unless stated otherwise;
parallel edges, isolated vertices, and empty graphs are permitted.
Acyclicity excludes every nonempty directed closed walk.  Categories and
groupoids are small in a fixed universe, with a larger universe available
for categories of such objects.  Categorical composition is written
right to left.  A category is weakly connected only if it is nonempty.
Tensor expressions carry specified orders and bracketings, and their
canonical transports use symmetric monoidal coherence.  Quotients by
relations, groupoid equivalences, and homotopy fibers are distinguished
throughout by their definitions.
\section{Acyclic categories and causal comparisons}\label{sec:comparisons}

The comparison theory depends on three properties of the target category.
Acyclicity excludes nonidentity endomorphisms and comparisons in both
directions between distinct functors.  Over a weakly connected source,
cancellation determines a comparison from any one of its components.
When comparisons into a free acyclic target are non-unique, common prefixes
and suffixes identify the transformation set with a single set of paths.

\subsection{Acyclic and cancellative targets}

\begin{definition}\label{cmp:def-acyclic}
A small category $D$ is \emph{acyclic} if every endomorphism is an
identity and the existence of arrows $a\to b$ and $b\to a$ implies
$a=b$.  It is \emph{cancellative} if every arrow is both a monomorphism
and an epimorphism.  A category is \emph{weakly connected} if it is
nonempty and any two objects are joined by a finite zigzag of arrows.
A finite category has finitely many objects and morphisms.
\end{definition}

A \emph{causal-net} is a finite acyclic directed multigraph; parallel
edges and isolated vertices are allowed.  We write $\mathrm{P}(G)$ for
its free path category.  Its morphisms are directed edge words, including
the empty word at each vertex.  A directed path cannot repeat a vertex,
so $\mathrm{P}(G)$ is finite and acyclic.  Cancellation of edge words
makes it cancellative.  We use the usual order for categorical
composition.  When manipulating edge words, we write $p\cdot q$ for the
path that first traverses $p$ and then $q$; thus $p\cdot q=q\circ p$.

The category $\mathsf{Cau}$ has causal-nets as objects and functors
between their path categories as morphisms \cite{Lu2023}.  The functor
$G\mapsto\mathrm{P}(G)$ identifies it, up to equivalence, with the full
subcategory of finite free acyclic categories: the generating graph of
a free category is recovered from its indecomposable nonidentity
arrows.  Admitting natural transformations gives the full strict
$2$-subcategory of $\mathsf{Cat}$ on these path categories, with
\[
  \mathsf{Cau}_2(G,H)=[\mathrm{P}(G),\mathrm{P}(H)].
\]
The functor-category operations and their interchange law are inherited
from $\mathsf{Cat}$ \cite{MacLane1998}.

\begin{proposition}\label{cmp:local-acyclicity}
For every small category $C$ and every acyclic category $D$, the
functor category $[C,D]$ is acyclic.  If $C$ and $D$ are finite, then
$[C,D]$ is finite.  If $D$ is cancellative, then $[C,D]$ is
cancellative.
\end{proposition}

\begin{proof}
An endomorphism $\eta:F\Rightarrow F$ has components
$\eta_x:F(x)\to F(x)$.  Acyclicity of $D$ makes every component an
identity, so $\eta$ is the identity transformation.  If there are
transformations $\eta:F\Rightarrow F'$ and $\theta:F'\Rightarrow F$,
then acyclicity gives $F(x)=F'(x)$ and
$\eta_x=\theta_x=1_{F(x)}$ for every $x$.  Naturality at an arbitrary
arrow $f:x\to y$ consequently gives $F(f)=F'(f)$, and hence $F=F'$.
This proves acyclicity.

When $C$ and $D$ are finite, there are only finitely many assignments of
objects and arrows defining functors, and finitely many families of
components defining natural transformations.  The functor category is
therefore finite.  Finally, an equality between composites of natural
transformations is an equality at every object.  If every arrow of $D$
is monic and epic, cancellation at each component makes every arrow of
$[C,D]$ monic and epic.
\end{proof}

\begin{corollary}\label{cmp:cartesian-closed}
The full subcategory of $\mathsf{Cat}$ on finite acyclic categories is
cartesian closed.  Its full subcategory on finite cancellative acyclic
categories is also cartesian closed.  In both cases, products and
exponentials are the ordinary categorical products and functor
categories.
\end{corollary}

\begin{proof}
The terminal category belongs to both classes.  A finite product is
finite, and acyclicity and cancellation hold componentwise.
Proposition~\ref{cmp:local-acyclicity} proves closure under functor
categories.  The usual currying bijection
\[
  \mathsf{Cat}(A\times C,D)\cong\mathsf{Cat}(A,[C,D])
\]
therefore restricts to each full subcategory.
\end{proof}

The finite free objects are not closed under these products.
For example, $[1]\times[1]$ is the four-object square poset, whose two
length-two routes agree.  Its four indecomposable arrows freely
generate a category with two distinct such routes.  The distinction
between free and cancellative targets will reappear in
Example~\ref{cmp:product-counterexample}.

\subsection{Evaluation and fixed boundary data}

\begin{theorem}[Evaluation and cancellation]\label{cmp:evaluation}
For a small category $D$, the following conditions are equivalent.
\begin{enumerate}
  \item Every arrow of $D$ is both monic and epic.
  \item For every weakly connected small category $C$ and every object
  $r\in C$, the evaluation functor
  \[
    \operatorname{ev}_r:[C,D]\longrightarrow D
  \]
  is faithful.
  \item Both evaluation functors
  $\operatorname{ev}_0,\operatorname{ev}_1:[[1],D]\to D$ are faithful.
\end{enumerate}
In particular, if $D$ is cancellative and $C$ is weakly connected, then
\begin{equation}\label{cmp:eq-evaluation-injection}
  \operatorname{Nat}(F,F')\longrightarrow D(F(r),F'(r)),
  \qquad \eta\longmapsto\eta_r,
\end{equation}
is injective for every $F,F':C\to D$.
\end{theorem}

\begin{proof}
Suppose every arrow of $D$ is monic and epic, and let
$\eta,\theta:F\Rightarrow F'$ have equal components at $r$.
For an arrow $f:x\to y$ in $C$, naturality gives
\[
  F'(f)\circ\eta_x=\eta_y\circ F(f),\qquad
  F'(f)\circ\theta_x=\theta_y\circ F(f).
\]
If $\eta_x=\theta_x$, epimorphy of $F(f)$ gives
$\eta_y=\theta_y$.  If $\eta_y=\theta_y$, monomorphy of $F'(f)$ gives
$\eta_x=\theta_x$.  Equality propagates along any zigzag from $r$,
proving faithfulness.  The implication from the second condition to
the third is immediate.

Assume the third condition.  Let $f:a\to b$ and let $u,v:b\to c$
satisfy $u\circ f=v\circ f$.  Regard $f$ as a functor $[1]\to D$.
The pairs $(u\circ f,u)$ and $(v\circ f,v)$ are natural
transformations from this functor to the constant functor at $c$.
They agree at $0$, so faithfulness of $\operatorname{ev}_0$ gives
$u=v$.  Thus $f$ is epic.  For monomorphy, let $u,v:z\to a$ satisfy
$f\circ u=f\circ v$.  The pairs $(u,f\circ u)$ and
$(v,f\circ v)$ are transformations from the constant functor at $z$
to the functor $f$.  They agree at $1$, so faithfulness of
$\operatorname{ev}_1$ gives $u=v$.  Thus $f$ is monic as well.
\end{proof}

Let $G$ be a causal-net, let $B\subseteq V(G)$ be a set of marked
vertices, and fix an object assignment $b:B\to\operatorname{Ob}(D)$.
We write $\operatorname{Fun}_b(\mathrm{P}(G),D)$ for the category whose
objects are functors $F$ with $F(x)=b(x)$ for $x\in B$, and whose
morphisms are natural transformations satisfying
$\eta_x=1_{b(x)}$ for $x\in B$.  Marked vertices need not be leaves
for the following result.

\begin{corollary}[Boundary rigidity]\label{cmp:boundary-poset}
Suppose $D$ is a finite cancellative acyclic category and $B$ meets
every weakly connected component of $G$.  Then
$\operatorname{Fun}_b(\mathrm{P}(G),D)$ is a finite poset, regarded as
a category.
\end{corollary}

\begin{proof}
Two parallel transformations in this category agree at a marked
vertex of each component.  Theorem~\ref{cmp:evaluation}, applied
componentwise, makes them equal.  Thus the category is thin.
It is finite and acyclic by Proposition~\ref{cmp:local-acyclicity}
and by restriction of its morphisms.  A thin acyclic category is a
poset.
\end{proof}

The marking hypothesis cannot be omitted uniformly.  For a single
unmarked source vertex and a target with two parallel edges
$a\rightrightarrows b$, the two constant functors at $a$ and $b$
have two distinct comparisons.

\begin{proposition}[Deciding a boundary comparison]\label{cmp:boundary-algorithm}
Let $G,H$ be causal-nets, let $B\subseteq V(G)$ meet every weakly
connected component, and let $F,F':\mathrm{P}(G)\to\mathrm{P}(H)$
agree on $B$.  Suppose that the image of each generating edge is
given as an explicit list of edges of $H$.  There is an algorithm
that decides whether a transformation $F\Rightarrow F'$ with
identity components on $B$ exists and returns it when it does.
If $h(H)$ is the maximum length of a directed path in $H$, with
$h(\varnothing)=0$, its running
time in edge-word operations is
\begin{equation}\label{cmp:eq-algorithm-bound}
  O\!\left(|V(H)|+|E(H)|+
       (|V(G)|+|E(G)|)(h(H)+1)\right).
\end{equation}
In particular, the time is polynomial in the explicit input size.
\end{proposition}

\begin{proof}
The empty source has one transformation and is dealt with immediately.
For each nonempty component, choose a marked root $r$, choose an
undirected spanning tree, and set $\eta_r=1_{F(r)}$.  Traverse the
tree.  For an edge $e:x\to y$, the required equation in edge-word
notation is
\begin{equation}\label{cmp:eq-word-naturality}
  F(e)\cdot\eta_y=\eta_x\cdot F'(e).
\end{equation}
If $\eta_x$ is known, test whether $F(e)$ is a prefix of
$\eta_x\cdot F'(e)$.  If it is, delete that prefix and assign the
remaining path to $\eta_y$; otherwise reject.  If the tree traversal
reaches the edge from $y$, test whether $F'(e)$ is a suffix of
$F(e)\cdot\eta_y$, delete it, and assign the remaining path to
$\eta_x$; reject if the suffix test fails.  Empty paths are included
in these operations, with their specified endpoints.

Every assignment is forced by~\eqref{cmp:eq-word-naturality}.
Consequently, a failure excludes any transformation.  After assigning
all vertices, check~\eqref{cmp:eq-word-naturality} on each non-tree
edge and check that the component at every marked vertex is an identity.
If these tests succeed, the equations hold on all generators and
therefore on all paths, so the constructed family is natural.  The
procedure decides existence.  Uniqueness
follows from Corollary~\ref{cmp:boundary-poset}.

Spanning forests and a topological ordering of $H$ can be constructed
in linear time.  Each component path, when it exists, has length at
most $h(H)$, and every concatenation or prefix or suffix test above
uses at most $2h(H)$ edge symbols.  There are linearly many tree
steps, remaining-edge tests, and boundary tests.  This proves
\eqref{cmp:eq-algorithm-bound}; the term $h(H)+1$ includes graphs
having no edges.  Since $h(H)\leq |V(H)|-1$ for a nonempty target,
the stated polynomial bound follows.  The algorithm concerns two
given functors and does not enumerate the functor category.
\end{proof}

\subsection{Positive transport in free groupoids}

For a directed graph $G$, let $\Pi(G)$ be its free groupoid.  Its
arrows are reduced words in edges and formal inverse edges; reduction
deletes adjacent inverse pairs.  The path category embeds faithfully
in $\Pi(G)$, because a positive edge word is already reduced.  A
functor $F:\mathrm{P}(G)\to\mathrm{P}(H)$ extends uniquely to
$\overline F:\Pi(G)\to\Pi(H)$.

\begin{proposition}[Transport and monodromy]\label{cmp:transport}
Let $G,H$ be causal-nets with $G$ weakly connected.  Fix a root $r$
and an undirected spanning tree of $G$, and let $t_x:r\to x$ denote the corresponding tree word in
$\Pi(G)$.  For every non-tree edge $e:x\to y$, put
\[
  \ell_e=t_y^{-1}\circ e\circ t_x\in\Pi(G)(r,r).
\]
For $F,F':\mathrm{P}(G)\to\mathrm{P}(H)$, evaluation at $r$
identifies $\operatorname{Nat}(F,F')$ with the paths
$w\in\mathrm{P}(H)(F(r),F'(r))$ satisfying the following two
conditions:
\begin{enumerate}
  \item for every vertex $x$, the groupoid arrow
  \begin{equation}\label{cmp:eq-transport}
    \eta_x(w)=
    \overline F'(t_x)\circ w\circ\overline F(t_x)^{-1}
  \end{equation}
  belongs to the positive path subcategory $\mathrm{P}(H)$;
  \item for every non-tree edge $e$,
  \begin{equation}\label{cmp:eq-monodromy}
    \overline F'(\ell_e)\circ w
      =w\circ\overline F(\ell_e).
  \end{equation}
\end{enumerate}
There are $|E(G)|-|V(G)|+1$ equations in the second condition.
\end{proposition}

\begin{proof}
If $\eta:F\Rightarrow F'$ is natural, its naturality equation can
be solved for an inverse source edge after passing to $\Pi(H)$.
It therefore holds for every signed edge word.  In particular,
naturality along $t_x$ gives~\eqref{cmp:eq-transport} with
$w=\eta_r$, and naturality along $\ell_e$ gives
\eqref{cmp:eq-monodromy}.  The components are positive by assumption.

Conversely, suppose $w$ satisfies the two conditions and define the
positive components by~\eqref{cmp:eq-transport}.  For a tree edge
$e:x\to y$, the identity $t_y=e\circ t_x$ holds in $\Pi(G)$,
irrespective of the direction in which the tree was traversed.
Formula~\eqref{cmp:eq-transport} then gives
$F'(e)\circ\eta_x=\eta_y\circ F(e)$ in $\Pi(H)$.
For a non-tree edge, substitute
$\ell_e=t_y^{-1}\circ e\circ t_x$ into
\eqref{cmp:eq-monodromy}.  Multiplying on the left by
$\overline F'(t_y)$ and on the right by
$\overline F(t_x)^{-1}$ yields the same naturality equation.
All arrows in that equation are positive, and the embedding
$\mathrm{P}(H)\to\Pi(H)$ is faithful.  Thus the equation holds in
$\mathrm{P}(H)$.  Naturality on generators proves naturality on all
paths.  Evaluation recovers $w$ because $t_r$ is empty, proving the
claimed bijection.  A spanning tree has $|V(G)|-1$ edges, which gives
the final count.
\end{proof}

\subsection{The factorization of non-unique comparisons}

The factorization rests on a property of parallel paths in an acyclic
graph: their common prefix and suffix cannot overlap unless all the paths
are equal.  The length of an edge word $p$ is written $|p|$.

\begin{lemma}\label{cmp:prefix-suffix}
Let $\mathcal R$ be a finite set containing at least two distinct
directed paths with the same endpoints in an acyclic graph $H$.
Let $p$ be their longest common prefix and $q$ their longest common
suffix.  Then
\begin{enumerate}
  \item no two distinct members of $\mathcal R$ are comparable by
  the prefix relation or by the suffix relation;
  \item for every $u\in\mathcal R$, one has
  $|p|+|q|<|u|$, so $u=p\cdot w_u\cdot q$ for a uniquely
  determined nonempty path $w_u$;
  \item adjoining a common suffix does not change the longest common
  prefix, and adjoining a common prefix does not change the longest
  common suffix.
\end{enumerate}
Adjoining a prefix to every member adjoins that prefix to the longest
common prefix; the corresponding assertion holds for suffixes.
\end{lemma}

\begin{proof}
If $v=u\cdot a$ and $u,v$ have the same endpoints, then $a$ is a
directed loop.  Acyclicity makes $a$ empty.  The suffix assertion is
proved in the same way, giving the first claim.

For the second claim, suppose that a member $u$ of length $L$ has
$|p|+|q|\geq L$.  Put $k=|p|$ and $l=|q|$.  The initial vertex
$c$ of $q$ occurs at position $L-l\leq k$ in $u$, and hence occurs
at that position in the common prefix $p$.  In any member $v$ of
length $M$, the same vertex $c$ consequently occurs at position
$L-l$ in its prefix $p$ and at position $M-l$ as the initial vertex
of its suffix $q$.  A directed path in an acyclic graph cannot visit
a vertex twice, so $M-l=L-l$ and $M=L$.  The prefix and suffix cover
all $L$ edge positions; since both are shared, $v=u$.  This holds
for every $v\in\mathcal R$, contradicting the existence of two
distinct members.  Thus $k+l<L$, and the intermediate word exists
uniquely.

By the first claim, the longest common prefix ends before the end of
every member.  At least two members have different next edges there.
Adjoining a suffix cannot alter that first disagreement.  The
argument for a common suffix is the reverse one.  Finally,
prepending the same word shifts the first disagreement by its
length, and appending the same word shifts the last disagreement in
the analogous way.  These observations prove the remaining claims.
\end{proof}

\begin{theorem}[Factorization of non-unique comparisons]\label{cmp:factorization}
Let $C$ be a weakly connected small category, let $H$ be a causal-net,
and let $F,F':C\to\mathrm{P}(H)$.  If
$\operatorname{Nat}(F,F')$ has at least two elements, then there are
vertices $d,c\in H$ and natural transformations
\[
  p:F\Rightarrow\Delta d,\qquad
  q:\Delta c\Rightarrow F'
\]
such that
\begin{equation}\label{cmp:eq-factorization}
  \mathrm{P}(H)(d,c)\xrightarrow{\ \cong\ }
  \operatorname{Nat}(F,F'),\qquad
  w\longmapsto q\circ\Delta(w)\circ p
\end{equation}
is a bijection.  Here $\Delta$ denotes the constant-functor embedding.
The components $p_x$ and $q_x$ can be chosen canonically as the
longest common prefix and longest common suffix, respectively, of
all components $\eta_x$ with $\eta\in\operatorname{Nat}(F,F')$.
\end{theorem}

\begin{proof}
We extract the common prefix and suffix at each object, use naturality to
identify their endpoints across the source, and then cancel them to obtain
a path independent of the source object.

Put $T=\operatorname{Nat}(F,F')$.  Evaluation at any object embeds
$T$ into a finite hom-set of $\mathrm{P}(H)$ by
Theorem~\ref{cmp:evaluation}; hence $T$ is finite even when $C$ is
infinite.  The same theorem shows that distinct transformations
have distinct components at every object.  Thus, for each $x$, the
set $\{\eta_x:\eta\in T\}$ contains at least two distinct parallel
paths.  Let $p_x,q_x$ be its longest common prefix and suffix.

For an arrow $f:x\to y$ in $C$, all transformations satisfy
\begin{equation}\label{cmp:eq-factor-naturality}
  F(f)\cdot\eta_y=\eta_x\cdot F'(f).
\end{equation}
Take the longest common prefix of the two families in this equality.
Lemma~\ref{cmp:prefix-suffix} gives
\begin{equation}\label{cmp:eq-prefix-transport}
  F(f)\cdot p_y=p_x.
\end{equation}
Taking the longest common suffix similarly gives
\begin{equation}\label{cmp:eq-suffix-transport}
  q_y=q_x\cdot F'(f).
\end{equation}
The endpoints of $p_x,p_y$ therefore agree, as do the initial
vertices of $q_x,q_y$.  Weak connectedness supplies common vertices
$d,c$ such that
\[
  p_x:F(x)\longrightarrow d,\qquad
  q_x:c\longrightarrow F'(x)
\]
for every $x$.  Equations~\eqref{cmp:eq-prefix-transport} and
\eqref{cmp:eq-suffix-transport} are precisely the naturality
conditions for $p:F\Rightarrow\Delta d$ and
$q:\Delta c\Rightarrow F'$.

Lemma~\ref{cmp:prefix-suffix} also shows that these prefix and suffix
words are disjoint inside every component, with a nonempty
intermediate path.  Write, uniquely,
\[
  \eta_x=p_x\cdot w_{\eta,x}\cdot q_x,
  \qquad w_{\eta,x}:d\longrightarrow c.
\]
Substituting this expression in~\eqref{cmp:eq-factor-naturality}
and using~\eqref{cmp:eq-prefix-transport} and
\eqref{cmp:eq-suffix-transport} yields
\[
  p_x\cdot w_{\eta,y}\cdot q_y
    =p_x\cdot w_{\eta,x}\cdot q_y.
\]
Cancellation gives $w_{\eta,x}=w_{\eta,y}$.  Weak connectedness
makes this path independent of $x$; denote it by $w_\eta$.
Thus every $\eta$ has the asserted form, with a unique intermediate
path.

Conversely, for any directed path $w:d\to c$, the composites
$p_x\cdot w\cdot q_x$ are defined.  The two transport equations
give
\[
  F(f)\cdot p_y\cdot w\cdot q_y
   =p_x\cdot w\cdot q_x\cdot F'(f),
\]
so these composites define a natural transformation.  Distinct
intermediate paths give distinct components by cancellation.
This proves the bijection and its stated canonical construction.
\end{proof}

\begin{corollary}[Topological rigidity]\label{cmp:topological-rigidity}
Under the hypotheses of Theorem~\ref{cmp:factorization}, the
existence of two distinct transformations $F\Rightarrow F'$ implies
that both maps
\[
  BF,BF':BC\longrightarrow B\mathrm{P}(H)
\]
are null-homotopic.  Consequently, if either induced homomorphism on
fundamental groups is nontrivial, then
$|\operatorname{Nat}(F,F')|\leq1$.
\end{corollary}

\begin{proof}
A natural transformation determines a functor from $C\times[1]$
to its target and hence a homotopy between the induced
classifying-space maps.  Apply this construction to
$p:F\Rightarrow\Delta d$ and $q:\Delta c\Rightarrow F'$.
The classifying-space map of a constant functor factors through a
point, so both maps are null-homotopic.  A null-homotopic map induces
the trivial homomorphism on the fundamental group; this property
is unchanged by the basepoint conjugation associated with a
homotopy.
\end{proof}

For $C=\mathrm{P}(G)$, the homotopy equivalences
$B\mathrm{P}(G)\simeq|G|$ and
$B\mathrm{P}(H)\simeq|H|$ identify the obstruction with the induced
map on the fundamental groups of the underlying graphs
\cite[Example~4.3]{Citterio2001}.  Proposition~\ref{cmp:transport}
expresses these maps using finitely many reduced loop words.

\begin{example}[A cancellative target with relations]\label{cmp:product-counterexample}
Let $A$ be the graph with two parallel edges $a_0\rightrightarrows a_1$,
and let $B$ have two parallel edges $u,v:b_0\rightrightarrows b_1$.
The category
\[
  D=\mathrm{P}(A)\times\mathrm{P}(B)
\]
is finite, cancellative, and acyclic.  Define
$F,F':\mathrm{P}(A)\to D$ by
\[
  F(x)=(x,b_0),\quad F(f)=(f,1_{b_0}),\qquad
  F'(x)=(x,b_1),\quad F'(f)=(f,1_{b_1}).
\]
The families $(1_x,u)_x$ and $(1_x,v)_x$ are distinct natural
transformations $F\Rightarrow F'$.  There are exactly two, by
evaluation at either source vertex.

Projection onto the first factor composes with either functor to
the identity of $\mathrm{P}(A)$.  Since
$B\mathrm{P}(A)\simeq S^1$, both induced fundamental-group
homomorphisms are nontrivial.  Thus the factorization and topological
rigidity conclusions require more than acyclicity and cancellation.
The commuting squares in $D$ supply the additional relations;
indeed $BD\simeq S^1\times S^1$.
\end{example}
\section{Minor obstructions and convex embeddings}
\label{min:section}

Inverse images give quotient--sub factorizations of formal minors.
The reverse ordering requires extending a fusion across an embedding,
which can create directed cycles.  A graph pushout characterizes when such
an extension exists, and path-convexity guarantees its existence.
We also construct a minor for which no sequence of gauge transformations
produces the reverse normal form.

\subsection{Classes of causal-net morphisms}
\label{min:classes}

Write $V(G)$ and $E(G)$ for the vertex and edge sets of a finite directed
multigraph $G$.  We distinguish the following classes of morphisms in
$\mathsf{Cau}$.

\begin{definition}\label{min:def-classes}
A morphism $q:G\to H$ is a \emph{coarse-graining} if it is surjective on
vertices, maps every generating edge to either a generating edge or an
identity, and every generating edge of $H$ is the image of a generating edge
of $G$.  It is a \emph{fusion} if, in addition, no generating edge is mapped
to an identity.  These classes are denoted by $\mathsf{CG}$ and
$\mathsf{FU}$, respectively.

A morphism $i:G\to H$ is an \emph{embedding} if it maps generating edges to
generating edges and is injective on both vertices and edges.  Its image is
then a directed subgraph of $H$.  We write $\mathsf{Emb}$ for this class.

An embedding $i:G\hookrightarrow H$ is \emph{path-convex} if every directed
path in $H$ whose endpoints belong to $i(V(G))$ is a path in the image
subgraph $i(G)$.  The class of path-convex embeddings is denoted by
$\mathsf{Emb}_{\mathrm{cvx}}$.
\end{definition}

These definitions of coarse-graining, fusion, and embedding agree with
\cite[Sections~2.1, 2.6, and 3.4]{Lu2023}.  Path-convexity includes paths of
length one.  In particular, a path-convex subgraph contains every ambient
edge between its vertices, as well as every intermediate vertex and edge
on an ambient path between them.  Equivalently, an embedding $i$ is
path-convex precisely when $\mathrm{P}(i)$ is a full functor.

\begin{lemma}\label{min:class-stability}
The classes $\mathsf{CG}$, $\mathsf{FU}$, $\mathsf{Emb}$, and
$\mathsf{Emb}_{\mathrm{cvx}}$ contain all isomorphisms and are closed under
composition.  A fusion preserves the length of every directed path.
If $q:G\to H$ is a coarse-graining, then
\[
 |V(H)|\leq |V(G)|,\qquad |E(H)|\leq |E(G)|.
\]
If $i:G\hookrightarrow H$ is an embedding, the opposite inequalities hold.
\end{lemma}

\begin{proof}
Surjectivity on vertices and the prescribed images of generating edges
are preserved by composition.  For the edge-surjectivity of a composite
$rq$, choose first a generating edge mapping under $r$ to the desired
target edge, and then a generating edge mapping to it under $q$.  A
composite of fusions contracts no edge.  Injectivity on vertices and edges
is also preserved by composition.

Suppose that $G\hookrightarrow H\hookrightarrow K$ are path-convex
embeddings.  A path in $K$ with endpoints in $G$ first belongs to $H$ by
convexity of $H\hookrightarrow K$, and then belongs to $G$ by convexity of
$G\hookrightarrow H$.  Thus their composite is path-convex.  A fusion
replaces each generating edge by exactly one generating edge, so it
preserves path length.  The cardinality inequalities follow from the
surjectivity or injectivity in Definition~\ref{min:def-classes}.
\end{proof}

\subsection{Inverse images and the obstruction to a right filling}
\label{min:corners}

Let $\mathcal Q$ and $\mathcal E$ be composition-closed classes in a category,
containing all isomorphisms.  A \emph{left filling} of a cospan
$A\xrightarrow{i}B\xleftarrow{q}C$, with $i\in\mathcal E$ and
$q\in\mathcal Q$, is a commutative square
\begin{equation}\label{min:eq-left-square}
\begin{tikzcd}
D \arrow[r,"j"] \arrow[d,"p"'] & C \arrow[d,"q"]\\
A \arrow[r,"i"'] & B
\end{tikzcd}
\end{equation}
with $p\in\mathcal Q$ and $j\in\mathcal E$.  A \emph{right filling} of
$A\xleftarrow{q}H\xrightarrow{i}C$ is a commutative square
\begin{equation}\label{min:eq-right-square}
\begin{tikzcd}
H \arrow[r,"i"] \arrow[d,"q"'] & C \arrow[d,"r"]\\
A \arrow[r,"j"'] & P
\end{tikzcd}
\end{equation}
with $r\in\mathcal Q$ and $j\in\mathcal E$.  The pair is
\emph{left-dominating} or \emph{right-dominating} when the corresponding
filling exists for every corner, and is \emph{balanced} when both
conditions hold.

\begin{proposition}\label{min:left-fillings}
Both $(\mathsf{CG},\mathsf{Emb})$ and
$(\mathsf{FU},\mathsf{Emb})$ are left-dominating.  Their left fillings can
be chosen to be pullbacks in $\mathsf{Cau}$.  If the given embedding is
path-convex, the embedding in the filling is path-convex as well.
\end{proposition}

\begin{proof}
After identifying $A$ with its image in $B$, define a subgraph $D\subseteq C$
by
\begin{equation}\label{min:eq-inverse-image}
 V(D)=q^{-1}(V(A)),\qquad
 E(D)=\{e\in E(C):q(e)\text{ is a morphism of }\mathrm{P}(A)\}.
\end{equation}
For a coarse-graining, the second condition retains every edge mapping to
an edge of $A$, together with every contracted edge mapping to an identity
at a vertex of $A$.  The restriction $p:D\to A$ is surjective on vertices
and generating edges, because $q$ is.  It is therefore a coarse-graining,
and it is a fusion when $q$ is a fusion.  The inclusion $D\hookrightarrow C$
provides the other side of~\eqref{min:eq-left-square}.

If $A$ is path-convex in $B$ and $\gamma$ is a path in $C$ with endpoints
in $D$, then $q(\gamma)$ is a path in $A$.  Concatenation in a free path
category has no cancellation.  Hence the image of every edge of $\gamma$
belongs to $\mathrm{P}(A)$, so $\gamma$ belongs to $D$.  Thus $D$ is
path-convex in $C$.  The pullback universal property, valid for arbitrary
causal-net functors in place of $q$, is proved in
Proposition~\ref{norm:inverse-image-pullback}.
\end{proof}

Let $\mathsf{Digraph}_{\mathrm{fin}}$ be the category of finite directed
multigraphs and graph homomorphisms.  Its objects may have loops and
directed cycles; a graph homomorphism sends an edge to an edge.  Pushouts
are obtained by taking the corresponding pushouts of vertex sets and edge
sets and using the induced source and target maps.

\begin{theorem}[Right-filling criterion]\label{min:right-filling-criterion}
Let $q:H\to A$ be a fusion of causal-nets and $i:H\hookrightarrow C$ an
embedding.  Form the pushout
\[
 P=A\sqcup_H C
\]
in $\mathsf{Digraph}_{\mathrm{fin}}$.  The following are equivalent:
\begin{enumerate}
\item The corner $A\xleftarrow{q}H\xrightarrow{i}C$ admits a right
filling with a fusion $C\to D$ and an embedding $A\hookrightarrow D$.
\item The graph $P$ has no directed cycle.
\end{enumerate}
When these conditions hold, the pushout square itself is such a filling,
and it is also a pushout in $\mathsf{Cau}$.
\end{theorem}

\begin{proof}
Identify $H$ with its image in $C$.  Since $q$ is surjective on vertices
and edges, every vertex and edge of $P$ has a representative in $C$.
Explicitly, its vertex set is obtained from $V(C)$ by identifying vertices
of $H$ having the same $q$-image, and its edge set is obtained from $E(C)$
by identifying edges of $H$ having the same $q$-image.  All vertices and
edges outside $H$ remain distinct.  The induced map $j:A\to P$ is
injective on vertices and edges, while $r:C\to P$ is surjective on both.
Both are graph homomorphisms.

If $P$ is acyclic, these statements say exactly that $j$ is an embedding
and $r$ is a fusion.  Conversely, suppose that a filling with target $D$
exists.  Its two maps are graph homomorphisms, so the pushout property
gives a graph homomorphism $P\to D$.  Every nonempty directed closed walk
in $P$ would map to a nonempty directed closed walk in $D$, since graph
homomorphisms do not contract edges.  As $D$ is acyclic, $P$ is acyclic.

Finally, suppose $P$ is acyclic and let $A\to X$ and $C\to X$ be
causal-net morphisms agreeing on $H$.  Regard their edge assignments as
graph homomorphisms to the underlying directed graph of
$\mathrm{P}(X)$, whose edges are all morphisms, including identities.
The graph pushout gives a unique such assignment on $P$.  Freeness then
extends it uniquely to a functor $\mathrm{P}(P)\to\mathrm{P}(X)$.
This is the pushout property in $\mathsf{Cau}$.
\end{proof}

\begin{example}\label{min:local-fusion-obstruction}
Let $H$ consist of two isolated vertices $x,z$, let $q:H\to A$ merge them
to a single vertex, and let $C$ be the single-edge graph $x\to z$.
The map $q$ is a fusion and $H\hookrightarrow C$ is an embedding.
Their graph pushout has one vertex and one loop.  Consequently this
corner has no fusion--embedding right filling.  In particular,
$(\mathsf{FU},\mathsf{Emb})$ is not balanced.
\end{example}

\begin{remark}\label{min:comparison-balanced}
The assertion that $(\mathsf{FU},\mathsf{Emb})$ is balanced appears in
\cite[Section~4.4]{Lu2023}, using its Lemma~4.2.7.  Example
\ref{min:local-fusion-obstruction} exhibits the obstruction to that
lemma: merging vertices after an ambient edge has been added can produce
a directed cycle.  Theorem~\ref{min:right-filling-criterion} specifies
exactly when that construction remains in the causal-net category.
\end{remark}

\subsection{Convex embeddings and two-sided fillings}
\label{min:convex}

\begin{lemma}\label{min:convex-pushout}
Under the hypotheses of Theorem~\ref{min:right-filling-criterion}, suppose
that $H\hookrightarrow C$ is path-convex.  Then $P=A\sqcup_H C$ is
acyclic, and $A\hookrightarrow P$ is path-convex.
\end{lemma}

\begin{proof}
Use the explicit description of $P$ in the proof of
Theorem~\ref{min:right-filling-criterion}.  Vertices outside the image of
$A$ correspond bijectively to vertices of $C\setminus H$.  An edge of $P$
outside $A$ has a unique representative in $C\setminus H$.

Consider a directed path segment in $P$ whose endpoints belong to $A$
and whose internal vertices lie outside $A$.  If the segment has any
edge outside $A$, its consecutive outside vertices and edges lift
uniquely to $C$, and its endpoints lift to vertices of $H$.  It therefore
gives a path in $C$ between vertices of $H$.  Path-convexity forces all
its edges to belong to $H$, a contradiction.  This also covers a
single outside edge between two vertices of $A$.  Splitting a general
path with endpoints in $A$ at its successive visits to $A$ shows that
every such path lies wholly in $A$.  Thus $A\hookrightarrow P$ is
path-convex.

A directed closed walk in $P$ avoiding $A$ would lift to a directed
closed walk in $C$.  One meeting $A$ lies entirely in $A$ by the preceding
argument.  Both possibilities contradict the acyclicity of $C$ and $A$.
Hence $P$ is acyclic.
\end{proof}

\begin{theorem}\label{min:convex-balanced}
The pair $(\mathsf{FU},\mathsf{Emb}_{\mathrm{cvx}})$ is balanced.
Its left fillings can be chosen as inverse-image pullbacks, and its
right fillings can be chosen as graph pushouts.  In both cases the
resulting embedding is path-convex.
\end{theorem}

\begin{proof}
Left fillings and their convexity are given by
Proposition~\ref{min:left-fillings}.  Lemma~\ref{min:convex-pushout} and
Theorem~\ref{min:right-filling-criterion} give the right fillings and
their convexity.
\end{proof}

\subsection{Formal minors and their two normal forms}
\label{min:formal}

\begin{definition}\label{min:formal-minor}
Let $\mathcal Q$ and $\mathcal E$ be composition-closed classes in a
category, containing all isomorphisms.  A \emph{formal minor} from $A$ to
$B$ is a finite word of oriented factors
\[
 T=(A=X_0\xleftrightarrow{\alpha_1}X_1
          \xleftrightarrow{\alpha_2}\cdots
          \xleftrightarrow{\alpha_n}X_n=B),
\]
where a forward factor $X_{k-1}\to X_k$ belongs to $\mathcal E$ and a
backward factor $X_k\to X_{k-1}$ belongs to $\mathcal Q$.  The orientation
is part of the data, including for isomorphisms.  Words compose by
concatenation, and the empty word is the identity.
\end{definition}

We use the following elementary gauge operations, in the terminology of
\cite[Section~4.1]{Lu2023}.
\begin{enumerate}
\item A \emph{dual transformation} interchanges the two boundary routes
around a commutative square of the form~\eqref{min:eq-left-square}.
\item A \emph{flip} replaces an isomorphism by its inverse with the
opposite orientation.
\item A \emph{composable reduction} replaces adjacent factors of the
same orientation by their composite.
\item A \emph{factor decomposition} is the inverse of a composable
reduction.
\item An \emph{automorphism deletion} removes a factor which is an
automorphism of its object.
\item An \emph{automorphism insertion} is the inverse operation.
\item An \emph{isomorphic transformation} replaces a word by a word of
the same orientation pattern through a family of vertex isomorphisms
making all factor squares commute.
\end{enumerate}
For fixed endpoints, the last operation allows endpoint automorphisms.
The \emph{fixed-endpoint gauge congruence} is the congruence generated by
these operations in arbitrary composable contexts.  Thus replacing a
subword by a gauge-equivalent subword is allowed.  The congruence is closed
under contexts by definition, even when a contextual instance requires
several elementary operations.  Section~\ref{norm:coherent} records these
instances as derivations.

\begin{definition}\label{min:normal-exact}
A \emph{quotient--sub normal form}, or \emph{roof}, is a minor
\[
 A\xleftarrow{q}D\xrightarrow{i}B,
 \qquad q\in\mathcal Q,\quad i\in\mathcal E.
\]
A \emph{sub--quotient normal form} is a minor
$A\xrightarrow{i}N\xleftarrow{q}B$ with the same class requirements.
Identity factors may be omitted.  A minor is \emph{exact} if its gauge
class contains normal forms of both kinds.
\end{definition}

\begin{theorem}\label{min:abstract-normal-forms}
If $(\mathcal Q,\mathcal E)$ is left-dominating, every formal minor has
a quotient--sub normal form.  If it is right-dominating, every formal
minor has a sub--quotient normal form.  These transformations use only
dual transformations, composable reductions, and the insertion or
deletion of identity factors.  In particular, every minor for a balanced
pair is exact.
\end{theorem}

\begin{proof}
For a word $T$ of length $n$, let
\[
 \operatorname{inv}(T)=
 \#\{(r,s):r<s,\ \alpha_r\text{ is forward and }
                         \alpha_s\text{ is backward}\}.
\]
If this number is positive, the orientation word contains an adjacent
forward--backward pair.  A left filling replaces this pair by a
backward--forward pair.  Its replacement removes exactly one inversion:
all other factors retain their order relative to both replaced positions.
After $\operatorname{inv}(T)$ such replacements, all backward factors
precede all forward factors.  Compose each of these two blocks.  An empty
block is represented by an omitted identity, giving a roof.

For the right-dominating statement, use the number of backward factors
occurring before forward factors and replace adjacent
backward--forward pairs by forward--backward pairs.  The same argument
gives a sub--quotient normal form.  The permitted operations are all
gauge operations, so the final assertion follows.
\end{proof}

\begin{corollary}\label{min:concrete-normal-forms}
Every $\mathsf{CG}/\mathsf{Emb}$ minor and every
$\mathsf{FU}/\mathsf{Emb}$ minor has a quotient--sub normal form.
Every $\mathsf{FU}/\mathsf{Emb}_{\mathrm{cvx}}$ minor has both normal
forms, and hence is exact.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{min:abstract-normal-forms} to
Proposition~\ref{min:left-fillings} and
Theorem~\ref{min:convex-balanced}.
\end{proof}

\subsection{A nonexact fusion minor}
\label{min:nonexact-subsection}

Let $P_m$ be the causal-net consisting of a single directed path of length
$m$, with vertices $0,\ldots,m$ and one edge from $k-1$ to $k$ for each
$k$.  Its only automorphism is the identity.

\begin{lemma}\label{min:path-fusion-rigidity}
Every fusion with source $P_m$ is an isomorphism.
\end{lemma}

\begin{proof}
Every two distinct vertices of $P_m$ are joined in one direction by a
nonempty directed path.  If a fusion identified them, this path would
map to a nonempty directed closed walk, because a fusion preserves path
length.  Thus the vertex map is injective and, by surjectivity,
bijective.  Distinct edges then have distinct ordered endpoint pairs,
so the edge map is also injective and bijective.  The map is an
isomorphism of directed graphs.
\end{proof}

Fix $A=P_2$ and $B=P_3$, and denote the three edges of $B$ in order by
$e_1,e_2,e_3$.

\begin{lemma}\label{min:two-edge-support}
Every formal $\mathsf{FU}/\mathsf{Emb}$ minor $T:A\rightsquigarrow B$
determines a two-element subset
\[
 I(T)\subseteq\{e_1,e_2,e_3\}.
\]
This subset is invariant under the fixed-endpoint gauge congruence.
\end{lemma}

\begin{proof}
We distinguish the two-edge and three-edge stages of the word.  Every
three-edge object is uniquely isomorphic to the target, so the transition
between these stages selects two target edges.  We then check that each
gauge operation preserves this selection.

The number of edges is nondecreasing along a formal minor, by
Lemma~\ref{min:class-stability}.  Thus every intermediate object has two
or three edges.  If an intermediate object $X$ has three edges, normalize
the suffix from $X$ to $B$ by
Corollary~\ref{min:concrete-normal-forms}:
\[
 X\xleftarrow{q}D\hookrightarrow B,
 \qquad q\in\mathsf{FU}.
\]
The graph $D$ must contain all three edges of $B$, and hence all its
vertices, so $D=B$.  Lemma~\ref{min:path-fusion-rigidity} implies that
$X\cong B$.  The isomorphism is unique, because $B$ is rigid.

Consider the first factor at which the edge count increases from two to
three.  It cannot be a backward fusion: that would be a fusion from a
graph isomorphic to $P_3$ onto a graph with two edges.  It is therefore an
embedding.  Identify its three-edge target with $B$ by the unique
isomorphism and define $I(T)$ to be the image of its two edges.  All
subsequent objects are isomorphic to $B$, and every subsequent factor is
an isomorphism.  This makes the definition independent of the chosen
description of the terminal part of the word.

We verify invariance under the generators of the congruence.  Within the
two-edge part of a word, every fusion or embedding is a bijection on
edges.  Within the three-edge part, every factor is an isomorphism.
Consequently composable reductions, factor decompositions, flips,
automorphism insertions and deletions, and isomorphic transformations
preserve the two-element image.  This reasoning also applies to these
operations in a larger context: endpoint automorphisms in a two-edge
stage permute its whole two-element edge set, and endpoint
automorphisms in a three-edge stage are identities after the unique
identification with $B$.

It remains to check a dual transformation.  If its two boundary
endpoints both have two edges, or both have three edges, the entire
square lies within the corresponding stage and cannot change $I$.
Suppose its left endpoint $X$ has two edges and its right endpoint $Z$
has three.  Write the two routes as
\[
 X\xrightarrow{e}Y\xleftarrow{q}Z,
 \qquad
 X\xleftarrow{p}W\xrightarrow{j}Z,
 \qquad qj=ep.
\]
The graph $Y$ has three edges: otherwise the fusion $q$ would contradict
Lemma~\ref{min:path-fusion-rigidity}.  Hence $q$ is an isomorphism.
The graph $W$ has two edges: if it had three, the fusion $p$ would give
the same contradiction.  The map $p$ is a bijection on edges, and the
equation $qj=ep$ identifies the two-edge images of $j$ and $e$ under the
unique identifications of $Y$ and $Z$ with $B$.  Thus the dual
transformation preserves $I$.  All generating operations, in every
context, preserve it.
\end{proof}

\begin{theorem}[A nonexact fusion minor]\label{min:nonexact-fusion}
Let $H\subseteq B=P_3$ be the subgraph obtained by deleting the middle
edge $e_2$ and retaining all four vertices.  Let $q:H\to A=P_2$ map
$e_1$ and $e_3$ to the first and second edges of $A$, respectively, and
identify the two middle vertices of $B$.  Then $q$ is a fusion, and
\[
 T=\bigl(A\xleftarrow{q}H\hookrightarrow B\bigr)
\]
is not exact, even when all seven gauge operations are allowed.
\end{theorem}

\begin{proof}
The specified map is surjective on vertices and edges and contracts no
edge, so it is a fusion.  Its support invariant is
$I(T)=\{e_1,e_3\}$.

Suppose $T$ were gauge equivalent to a sub--quotient normal form
\[
 A\xrightarrow{j}N\xleftarrow{r}B,
 \qquad j\in\mathsf{Emb},\quad r\in\mathsf{FU}.
\]
Lemma~\ref{min:path-fusion-rigidity} makes $r$ an isomorphism.  Under the
resulting identification $N=B$, an embedding of $P_2$ into $P_3$ uses
two consecutive edges.  Thus this normal form has support either
$\{e_1,e_2\}$ or $\{e_2,e_3\}$.  Both contradict
Lemma~\ref{min:two-edge-support}.
\end{proof}

The support invariant rules out every gauge-equivalent sub--quotient
form, extending the local obstruction of
Example~\ref{min:local-fusion-obstruction}.  It therefore disproves the
claim in~\cite[Section~4.4]{Lu2023} that all fusion minors are exact for
unrestricted embeddings.
Indeed, if endpoint-changing isomorphic transformations are allowed along
a gauge sequence, every source remains isomorphic to $P_2$ and every
target remains isomorphic to $P_3$.  The rigidity of these two paths gives
unique identifications of all endpoints with the fixed $A$ and $B$.
Transporting the sequence along these identifications produces
fixed-endpoint operations, to which the support invariant applies.
The path-convex hypothesis in
Corollary~\ref{min:concrete-normal-forms} supplies a class for which the
two normal forms coexist.
\section{Canonical normalization and coherent presentations}
\label{norm:section}

Inverse-image fillings interpret formal minors as partial maps in the
opposite direction.  This interpretation determines a canonical roof
and a normalization algorithm.  General commutative fillings relate
partial maps by domain refinement.  We describe the resulting quotient
categories and present their relations in strict $(2,1)$-categories.

\subsection{Pullbacks along graph embeddings}
\label{norm:pullbacks}

An embedding identifies its source with a subgraph of its target.  We
will use this identification when taking inverse images.  For a functor
$F:\mathrm{P}(C)\to\mathrm{P}(B)$ and a subgraph $A\subseteq B$, define
\begin{equation}\label{norm:eq-inverse-image}
\begin{split}
 V(F^{-1}A)&=\{x\in V(C):F(x)\in V(A)\},\\
 E(F^{-1}A)&=\{e\in E(C):F(e)\in\operatorname{Mor}(\mathrm{P}(A))\}.
\end{split}
\end{equation}
The edge condition includes edges mapped to identities at vertices of
$A$.  Every retained edge has both endpoints in the specified vertex
set, so~\eqref{norm:eq-inverse-image} defines a subgraph.

\begin{proposition}[Inverse-image pullback]\label{norm:inverse-image-pullback}
For every causal-net morphism $F:C\to B$ and embedding $i:A\hookrightarrow B$,
the inverse-image graph $D=F^{-1}(i(A))$ is a causal-net.  Restriction and
inclusion give a pullback square
\begin{equation}\label{norm:eq-pullback}
\begin{tikzcd}
D \arrow[r,hook,"j"] \arrow[d,"F_A"'] & C \arrow[d,"F"]\\
A \arrow[r,hook,"i"'] & B
\end{tikzcd}
\end{equation}
in $\mathsf{Cau}$.  In fact,
\[
 \mathrm{P}(D)\cong
 \mathrm{P}(A)\times_{\mathrm{P}(B)}\mathrm{P}(C)
\]
in $\mathsf{Cat}$.  If $F$ is a coarse-graining or a fusion, then $F_A$
belongs to the same class.  If $i$ is path-convex, then $j$ is path-convex.
\end{proposition}

\begin{proof}
It suffices to treat $i$ as the inclusion of $A$ in $B$.  The graph $D$
is a subgraph of the finite acyclic graph $C$, so it is finite and acyclic.
The restriction $F_A$ is defined on vertices and edges by
\eqref{norm:eq-inverse-image} and extends to paths by concatenation.

A path
$\gamma=e_m\cdots e_1$ in $C$ has $F(\gamma)$ in $\mathrm{P}(A)$ if and
only if $\gamma$ is a path in $D$.  For an identity path this is the
vertex condition in~\eqref{norm:eq-inverse-image}.  For a nonempty path,
the reverse implication follows by composition.  For the forward
implication, write each $F(e_k)$ as a
possibly empty word of edges of $B$.  Their concatenation belongs to
$\mathrm{P}(A)$.  Since no letters can cancel, every nonempty word
$F(e_k)$ uses only edges of $A$.  Its intermediate objects, and the
objects supporting any empty words, are vertices of that same path in
$A$.  Thus every edge and vertex of $\gamma$ belongs to $D$.

The objects of the categorical pullback are pairs $(a,c)$ with $i(a)=F(c)$.
Since $i$ is injective on vertices, these pairs are in bijection with
$V(D)$.  A morphism in the pullback is a pair of paths $(\alpha,\gamma)$
with $i(\alpha)=F(\gamma)$.  The path $\alpha$ is unique when it exists,
and the preceding characterization says exactly that $\gamma$ belongs
to $\mathrm{P}(D)$.  These bijections preserve identities and
concatenation, proving the displayed isomorphism and the pullback
property in $\mathsf{Cau}$.

For a coarse-graining, every vertex of $A$ has a preimage vertex in $D$,
and every generating edge of $A$ has a preimage generating edge in $D$.
Its restriction maps edges to edges or identities.  It is therefore a
coarse-graining.  The restriction contracts no edge when $F$ is a
fusion.  Finally, a path in $C$ between vertices of $D$ has an image path
whose endpoints are in $A$.  If $A$ is path-convex, this image lies in
$\mathrm{P}(A)$; the same characterization makes the original path a
path in $D$.  This proves path-convexity of $j$.
\end{proof}

\begin{lemma}\label{norm:inverse-image-composition}
For causal-net morphisms $G:D\to C$ and $F:C\to B$ and a subgraph
$A\subseteq B$, one has an equality of subgraphs
\[
 (FG)^{-1}(A)=G^{-1}(F^{-1}(A)).
\]
\end{lemma}

\begin{proof}
The equality on vertices is immediate.  For an edge $e$ of $D$, the
condition $F(G(e))\in\mathrm{P}(A)$ is equivalent, by the path
characterization in the preceding proof, to
$G(e)\in\mathrm{P}(F^{-1}(A))$.  These are precisely the two edge
membership conditions.
\end{proof}

\subsection{Partial maps and refinement}
\label{norm:partial-maps}

Let $\mathcal Q$ be a composition-closed class of causal-net morphisms
containing all isomorphisms and stable under the pullbacks of
Proposition~\ref{norm:inverse-image-pullback}.  Both $\mathsf{CG}$ and
$\mathsf{FU}$ satisfy these conditions.  The class of all causal-net
morphisms is another example.

\begin{definition}\label{norm:roof-refinement-poset}
For causal-nets $A,B$, let $\mathcal R_{\mathcal Q}(A,B)$ have as objects
pairs
\[
 (D,f),\qquad D\subseteq B,\qquad f:D\to A\text{ in }\mathcal Q.
\]
Set $(D,f)\leq(E,g)$ if $D\subseteq E$ and $g|_D=f$.  The pair represents
the roof $A\xleftarrow{f}D\hookrightarrow B$.  Its partial-map direction
is from $B$ to $A$, opposite to the direction $A\rightsquigarrow B$ of
the formal minor.
\end{definition}

The relation in Definition~\ref{norm:roof-refinement-poset} is a partial
order: reflexivity and transitivity follow from restriction, and mutual
extension forces equality of both domains and maps.

\begin{proposition}\label{norm:partial-map-category}
The posets $\mathcal R_{\mathcal Q}(A,B)$ are the hom-categories of a
strict $2$-category $\mathsf{Ref}_{\mathcal Q}$.  Its objects are
causal-nets.  If $T=(D,f):A\rightsquigarrow B$ and
$S=(E,g):B\rightsquigarrow C$, their composite is
\begin{equation}\label{norm:eq-partial-composition}
 S\circ T=
 \bigl(g^{-1}(D),\;f\circ g|_{g^{-1}(D)}\bigr),
\end{equation}
where $g^{-1}(D)$ is regarded as a subgraph of $C$.  The identity at $A$
is $(A,\mathrm{id}_A)$.
\end{proposition}

\begin{proof}
Pullback stability gives $g|_{g^{-1}(D)}:g^{-1}(D)\to D$ in
$\mathcal Q$.  Closure under composition then makes
\eqref{norm:eq-partial-composition} a valid object of
$\mathcal R_{\mathcal Q}(A,C)$.

For three composable pairs, the two iterated domains agree by
Lemma~\ref{norm:inverse-image-composition}, applied also to the relevant
restrictions.  On that common domain, both maps are the same composite
of the three functors.  Thus composition is strictly associative.
Inverse image under an identity, and inverse image of the entire target,
give the two strict unit laws.

Suppose $(D,f)\leq(D',f')$ and $(E,g)\leq(E',g')$.  The defining
restrictions imply
\[
 g^{-1}(D)\subseteq(g')^{-1}(D'),
\]
and the two composite maps agree on the smaller domain.  Hence
composition is monotone in the two variables jointly.  It therefore
defines a functor between the product hom-poset and the target hom-poset.
The strict associativity and unit equalities already proved are
equalities of these functors.  This gives a strict $2$-category; its
interchange law also follows from uniqueness of morphisms in a poset.
\end{proof}

Write $\mathsf{PM}_{\mathcal Q}$ for the underlying ordinary category
obtained by retaining all the pairs $(D,f)$ as distinct morphisms and
forgetting the order relations.  This is the opposite-direction
partial-map construction for graph embeddings, restricted to maps in
$\mathcal Q$; partial-map categories and their restriction structure
are studied in~\cite{CockettLack2002}.

\begin{proposition}\label{norm:roofs-and-refinements}
Every roof $A\xleftarrow{q}M\xrightarrow{i}B$, with $q\in\mathcal Q$
and $i\in\mathsf{Emb}$, determines the unique pair
\begin{equation}\label{norm:eq-roof-image}
 \bigl(i(M),\;q\circ(i:M\xrightarrow{\sim}i(M))^{-1}\bigr).
\end{equation}
Two roofs determine the same pair if and only if there is an apex
isomorphism commuting with both legs, and that isomorphism is unique.
More generally, maps of apices commuting with both legs correspond to
the order relations of $\mathcal R_{\mathcal Q}(A,B)$.
\end{proposition}

\begin{proof}
An embedding is an isomorphism onto its image subgraph, so
\eqref{norm:eq-roof-image} is defined and its map belongs to
$\mathcal Q$.  An apex isomorphism commuting with both legs preserves
the image subgraph and its map to $A$.  Conversely, equality of the two image pairs gives
the unique apex isomorphism obtained by passing through their common
image in $B$.

If $u:M\to N$ is any causal-net morphism satisfying $j u=i$ for two
embeddings $i:M\hookrightarrow B$ and $j:N\hookrightarrow B$, then $u$
is itself an embedding.  Indeed, $j$ preserves path length, while $i$
sends each edge to an edge, so $u$ sends each edge to an edge; injectivity
on vertices and edges follows from the injectivity of $i$.  Such a map
exists precisely when $i(M)\subseteq j(N)$.  The remaining equality of
the left legs is precisely agreement of the two partial maps on that
subgraph.  Uniqueness follows from the injectivity of $j$.
\end{proof}

In particular, an apex automorphism preserving the right leg of a roof
is the identity.  The topology of the nerve of the refinement poset
records additional information from its noninvertible morphisms; an
explicit family appears in Proposition~\ref{ex:refinement-sphere}.

\subsection{Cartesian normalization and its uniqueness}
\label{norm:canonical}

For the following constructions, one may work in a small concrete model
of $\mathsf{Cau}$ closed under subgraphs, for example with finite vertex
and edge sets contained in fixed countable sets.

Let $\mathsf W_{\mathcal Q,\mathsf{Emb}}$ denote the category of formal
minor words.  Interpret a forward embedding $i:A\hookrightarrow B$ and
a backward factor $q:B\to A$ by
\begin{equation}\label{norm:eq-generator-interpretation}
\begin{split}
 \mathcal N(i^+)&=(i(A),i^{-1}),\\
 \mathcal N(q^-)&=(B,q).
\end{split}
\end{equation}
The superscripts record the word orientation; $q^-$ is a formal symbol,
not an inverse functor.  Concatenation and
Proposition~\ref{norm:partial-map-category} extend these assignments
uniquely to a functor
\[
 \mathcal N:\mathsf W_{\mathcal Q,\mathsf{Emb}}
               \longrightarrow\mathsf{PM}_{\mathcal Q}.
\]
Write $\mathcal N(T)=(D_T,\nu_T)$.

A \emph{cartesian dual transformation} is a dual transformation whose
square is a pullback.  In the \emph{cartesian congruence}, we allow
cartesian dual transformations, composable reductions and their
inverses, insertion and deletion of identity factors, flips, and
isomorphic transformations whose two endpoint isomorphisms are
identities.  Nontrivial automorphism factors are retained in this
congruence.

\begin{theorem}[Canonical cartesian normal form]
\label{norm:canonical-normal-form}
Every formal $\mathcal Q/\mathsf{Emb}$ minor $T:A\rightsquigarrow B$
is cartesian equivalent to
\begin{equation}\label{norm:eq-canonical-roof}
 A\xleftarrow{\nu_T}D_T\hookrightarrow B.
\end{equation}
The following additional statements hold.
\begin{enumerate}
\item Every cartesian gauge operation preserves $\mathcal N(T)$.
\item Orient cartesian dual transformations from a forward--backward
pair to a backward--forward pair, and orient composable reductions and
identity deletions toward shorter words.  Every reduction sequence
terminates.  Any two resulting roofs admit a unique apex isomorphism
commuting with their two legs, after omitted identity legs are restored.
\item Two formal minors are cartesian equivalent if and only if they
have the same image under $\mathcal N$.
\end{enumerate}
\end{theorem}

\begin{proof}
For a cartesian square~\eqref{norm:eq-pullback}, the partial map
interpreting the route $A\hookrightarrow B\xleftarrow{F}C$ has domain
$F^{-1}(A)$ and map $F_A$.  This is exactly the pair interpreting the
other route $A\xleftarrow{F_A}D\hookrightarrow C$.  The two words
therefore have the same interpretation.  Every other pullback filling
is uniquely isomorphic to this one over both legs and determines the
same image pair.  Composing two forward factors
amounts to composing their partial inverses, and composing two backward
factors amounts to composing their total maps.  Units and flips also
preserve~\eqref{norm:eq-generator-interpretation}.

For an isomorphism of words with vertex isomorphisms $u_0,\ldots,u_n$,
each factor interpreted in the opposite partial-map direction is
conjugated by $u_{k-1}$ on its target and $u_k^{-1}$ on its source.
These intermediate conjugations cancel in the composite.  When
$u_0=u_n=\mathrm{id}$, the resulting partial map has the same domain
and the same values.  All these equalities are preserved under
concatenation, because $\mathcal N$ is a functor.  This proves the
first statement.

For termination, use the lexicographically ordered pair
$(\operatorname{inv}(T),\ell(T))$, where $\ell(T)$ is word length and
$\operatorname{inv}$ is defined in the proof of
Theorem~\ref{min:abstract-normal-forms}.  A leftward cartesian swap
decreases the first entry by one.  A composable reduction or identity
deletion never increases the first entry and strictly decreases the
second.  Thus no infinite reduction sequence exists.

Every irreducible orientation word consists of a backward block followed
by a forward block, each containing at most one factor.  Pullback
stability supplies each required swap, so the argument of
Theorem~\ref{min:abstract-normal-forms} gives a roof
$A\xleftarrow{q}M\xrightarrow{i}B$.  Its interpretation is
\eqref{norm:eq-roof-image}; since interpretation is unchanged, that pair
is $(D_T,\nu_T)$.  Transporting the apex along its embedding onto its
image identifies this roof with~\eqref{norm:eq-canonical-roof}.  This
transport is an isomorphic transformation with identity endpoint maps.
Proposition~\ref{norm:roofs-and-refinements} gives the asserted uniqueness
of comparison isomorphisms between all resulting roofs.

Finally, cartesian equivalence implies equality of interpretations by
the first statement.  If two interpretations are equal, normalize both
words to~\eqref{norm:eq-canonical-roof}.  The resulting roofs are the
same after the indicated apex transports, so the original words are
cartesian equivalent.
\end{proof}

The unique comparison isomorphisms in
Theorem~\ref{norm:canonical-normal-form} commute in every diagram of
normalized roofs: two composites with the same source and target are
maps of apices preserving both legs, hence equal.  This supplies the
associativity and unit coherence of the roof description.  Formal
derivation paths are retained separately by the presentations in
Section~\ref{norm:coherent}.

\begin{proposition}[General fillings as refinements]
\label{norm:noncartesian-refinement}
Let $A\xrightarrow{i}B\xleftarrow{q}C$ be a corner, and let
$A\xleftarrow{p}D\xrightarrow{j}C$ be any commuting filling with
$p\in\mathcal Q$ and $j\in\mathsf{Emb}$.  There is a unique map from
this roof to the cartesian filling, commuting with both legs.  It is an
embedding.  Consequently the pair interpreted by the given roof is a
refinement of the pair interpreted by the original corner.
\end{proposition}

\begin{proof}
The pullback property gives a unique map $u:D\to q^{-1}(i(A))$.
Its composite with the inclusion into $C$ is $j$, so
Proposition~\ref{norm:roofs-and-refinements} makes $u$ an embedding.
The equality of the left legs gives the required restriction equality.
\end{proof}

\begin{example}\label{norm:nonunique-general-fillings}
For discrete causal-nets, let $A$ be a singleton, let $C$ have two
vertices, and let $q:C\to A$ be the unique map.  The corner
$A\xrightarrow{\mathrm{id}}A\xleftarrow{q}C$ has the cartesian filling
$A\xleftarrow{q}C\xrightarrow{\mathrm{id}}C$.  Choosing either
vertex of $C$ gives a filling whose apex has one vertex instead of two.
Allowing all commutative fillings therefore identifies partial maps
with different domains; cartesian normalization
retains the full inverse-image domain.
\end{example}

\subsection{An explicit normalization algorithm}
\label{norm:algorithm}

The partial-map description computes the normal roof by scanning the word
from right to left.  Assume that $\mathcal Q$ is
$\mathsf{CG}$ or $\mathsf{FU}$.  For a word
$T=(X_0,\alpha_1,X_1,\ldots,\alpha_n,X_n)$, put $B=X_n$ and initialize
$D=B$, $f=\mathrm{id}_B$.  Process the factors for $k=n,n-1,\ldots,1$.
At the beginning of step $k$, the maintained map is $f:D\to X_k$.
\begin{enumerate}
\item If $\alpha_k$ is a backward factor $q:X_k\to X_{k-1}$, retain
$D$ and replace $f$ by $qf$.
\item If $\alpha_k$ is a forward embedding $i:X_{k-1}\hookrightarrow X_k$,
replace
\begin{equation}\label{norm:eq-algorithm-embedding}
 D\longleftarrow f^{-1}(i(X_{k-1})),\qquad
 f\longleftarrow i^{-1}f|_D.
\end{equation}
\end{enumerate}
In~\eqref{norm:eq-algorithm-embedding}, the inverse is the isomorphism
from the image subgraph to $X_{k-1}$, and the restriction uses the new
domain.  At termination output $X_0\xleftarrow{f}D\hookrightarrow B$.

\begin{theorem}[Complexity of normalization]\label{norm:linear-scan}
The algorithm computes $(D_T,\nu_T)$ of
Theorem~\ref{norm:canonical-normal-form}.  Suppose the word has $n\geq1$
factors and
\[
 M=\max\bigl\{1,\max_{0\leq k\leq n}
                    (|V(X_k)|+|E(X_k)|)\bigr\}.
\]
Index vertices and edges by consecutive integers and represent every
factor by its vertex-image array and edge-image array, with an edge
image tagged as an edge or an identity.  Then the algorithm uses
$O(nM)$ deterministic array operations and $O(M)$ auxiliary storage
beyond the input.  Its maintained domain is always a subgraph of $B$
and only decreases.  For the empty word, initialization directly gives
the identity roof in $O(M)$ operations.
\end{theorem}

\begin{proof}
After initialization, $(D,f)$ interprets the empty suffix.  If a backward
factor is prepended, formula~\eqref{norm:eq-partial-composition} composes
$f$ with the total map $q$, leaving its domain unchanged.  If a forward
factor is prepended, its interpretation is the partial inverse of $i$,
and the same formula is exactly~\eqref{norm:eq-algorithm-embedding}.
Induction on the processed suffix proves correctness.  Pullback
stability and closure under composition ensure at every step that
$f$ remains in $\mathcal Q$.

For a backward factor, each maintained vertex image requires one array
lookup.  An edge already mapped to an identity remains an identity at
the new vertex image.  An edge mapped to a generating edge is updated
by one lookup in the edge-image array of $q$.  Thus this step costs
$O(|V(D)|+|E(D)|)$.

For a forward factor, construct inverse arrays for the images of its
vertices and edges in $X_k$, marking indices outside the images.
Their construction costs $O(M)$.  Retain a vertex of $D$ precisely when
its current image is marked as a vertex in the image of $i$.  Retain an
edge precisely when its current image is either an edge in the image
of $i$ or an identity at a retained image vertex.  The source and target
conditions then hold automatically.  The inverse arrays give the new
images of all retained vertices and edges.  This also costs $O(M)$.

There are $n$ steps, and the domain is always a subgraph of $B$, so the
time bound follows.  The maintained membership and image arrays, and
the inverse arrays for the current factor, occupy $O(M)$ storage and
can be reused at each step.  All assertions use the stated indexed
representation; they count scalar operations on its indices.
\end{proof}

\subsection{The two fixed-endpoint quotient categories}
\label{norm:quotient-comparisons}

Let $\equiv_{\mathrm{cart}}$ be the cartesian congruence used in
Theorem~\ref{norm:canonical-normal-form}.  Let
$\equiv_{\square}$ be generated by the same operations with arbitrary
commutative dual squares in place of pullback squares.  In both
congruences, word isomorphisms have identity maps at their two endpoints,
and nontrivial automorphisms are retained as factors.

For the strict $2$-category $\mathsf{Ref}_{\mathcal Q}$, define
$\pi_0\mathsf{Ref}_{\mathcal Q}$ to have the same objects and hom-sets
$\pi_0\mathcal R_{\mathcal Q}(A,B)$.  Here two objects of a poset are
in the same component when they can be joined by a finite zigzag of
order relations.  Joint monotonicity in
Proposition~\ref{norm:partial-map-category} induces its composition.

\begin{theorem}[Fixed-endpoint comparison]\label{norm:quotient-comparison}
There are isomorphisms of ordinary categories, identity on objects,
\begin{equation}\label{norm:eq-comparisons}
 \mathsf W_{\mathcal Q,\mathsf{Emb}}/\!\equiv_{\mathrm{cart}}
       \ \cong\ \mathsf{PM}_{\mathcal Q},
 \qquad
 \mathsf W_{\mathcal Q,\mathsf{Emb}}/\!\equiv_{\square}
       \ \cong\ \pi_0\mathsf{Ref}_{\mathcal Q}.
\end{equation}
\end{theorem}

\begin{proof}
The first isomorphism is induced by $\mathcal N$.  Every partial pair is
represented by its roof word.  Equality of interpretations is exactly
cartesian equivalence by
Theorem~\ref{norm:canonical-normal-form}.  This proves bijectivity on
hom-sets and compatibility with composition.

For the second comparison, a general dual square changes the
interpretation by a refinement, by
Proposition~\ref{norm:noncartesian-refinement}.  In a context, joint
monotonicity preserves that refinement.  All other generators preserve
the partial map itself.  Hence interpretation followed by taking the
component induces a functor to $\pi_0\mathsf{Ref}_{\mathcal Q}$.

Conversely, let $(D,f)\leq(E,g)$ in $\mathcal R_{\mathcal Q}(A,B)$.
Their defining equality $g|_D=f$ gives a commutative square
\begin{equation}\label{norm:eq-refinement-square}
\begin{tikzcd}
D \arrow[r,hook] \arrow[d,"f"'] & E \arrow[d,"g"]\\
A \arrow[r,"\mathrm{id}_A"'] & A.
\end{tikzcd}
\end{equation}
Its dual transformation relates
$A\xleftarrow{f}D\hookrightarrow E$ to
$A\xrightarrow{\mathrm{id}}A\xleftarrow{g}E$.
Append $E\hookrightarrow B$, compose the adjacent embeddings, and
delete the identity factor.  The two resulting words are exactly the
roofs for $(D,f)$ and $(E,g)$.  Thus every refinement, and consequently
every zigzag of refinements, is realized by $\equiv_{\square}$.

Normalize arbitrary words to their roofs by cartesian moves.  If their
interpretations lie in the same component, the preceding construction
connects those roofs by $\equiv_{\square}$.  This proves injectivity on
hom-sets; surjectivity again follows because every partial pair has a
roof word.  All constructions respect concatenation, completing the
proof.
\end{proof}

\begin{proposition}\label{norm:full-gauge-further-quotient}
The fixed-endpoint gauge congruence of Section~\ref{min:formal} is
obtained from $\equiv_{\square}$ by imposing
\begin{equation}\label{norm:eq-auto-erasure}
 \alpha^+\equiv 1_X
 \qquad\text{for every automorphism }\alpha:X\to X,
\end{equation}
and taking the congruence generated by these relations.  Here $1_X$
denotes the empty word.  These relations act at every intermediate
object of a composite.
\end{proposition}

\begin{proof}
Forward automorphism deletions are precisely
\eqref{norm:eq-auto-erasure}; backward deletions follow by a flip.
Insertion is the inverse relation.  The remaining difference is that
an isomorphic transformation in the full gauge congruence may use
nonidentity endpoint automorphisms.  A word isomorphism with components
$u_0,\ldots,u_n$ replaces each factor by its conjugate.  Factor
decomposition and flips express the transformed word as the original
word preceded by $u_0^{-1}$ and followed by $u_n$, with internal
isomorphisms cancelling in pairs.  After applying
\eqref{norm:eq-auto-erasure} to its two boundary factors, the words are
equivalent.  The same calculation in an arbitrary context proves that
all the operations of Section~\ref{min:formal} are generated.  The
reverse containment follows because every operation and every
relation~\eqref{norm:eq-auto-erasure} is among those gauge operations.
\end{proof}

\begin{example}\label{norm:intermediate-automorphism}
The additional quotient in
Proposition~\ref{norm:full-gauge-further-quotient} can identify distinct
components even when both endpoints have trivial automorphism groups.
Take $\mathcal Q$ to be the isomorphisms, let $A$ be one vertex, and let
$B$ consist of an edge $a\to c$ and an isolated vertex $b$.
The poset $\mathcal R_{\mathcal Q}(A,B)$ has three isolated objects,
corresponding to the three choices of a one-vertex domain.

Let $K$ be the two-vertex subgraph with vertices $a,b$ and no edges, and
let $\sigma:K\to K$ exchange them.  The two embeddings $A\to K$
selecting $a$ and $b$ become gauge equivalent after inserting
$\sigma$ and composing it with the first embedding.  Appending the
fixed inclusion $K\hookrightarrow B$ identifies the corresponding two
roof classes.  Both $A$ and $B$ are rigid, so their endpoint automorphism
groups cannot identify these two roof classes.
\end{example}

\subsection{Contextual derivations and Peiffer interchange}
\label{norm:coherent}

Contextual derivations and interchange relations give strict
$(2,1)$-categorical presentations of the preceding congruences.
The construction follows the higher-dimensional rewriting
approach of~\cite{GuiraudMalbos2012}.

Let $\Sigma_0$ be the object set of a small category, and let $\Sigma_1$
be the directed graph with a tagged generator $e^+$ for each
$\mathcal E$-morphism and a reverse-direction tagged generator $q^-$
for each $\mathcal Q$-morphism.  Its free path category is the word
category $\mathsf W$.  Let $\mathcal R$ be a set of generating
relations
\[
 \rho:s(\rho)\Longrightarrow t(\rho)
\]
between parallel words.  Each generator will be invertible as a
$2$-cell.  Thus a reduction and its inverse decomposition are represented
by one generator and its formal inverse.  Identity relations need not
be included as separate generators.

For the cartesian presentation, take composition and unit relations,
flips, cartesian dual relations, and endpoint-identity word
isomorphisms.  For the square presentation, allow every commutative
dual square.  For the full fixed-endpoint gauge presentation, add the
automorphism-erasure generators~\eqref{norm:eq-auto-erasure}.  By
Proposition~\ref{norm:full-gauge-further-quotient}, their generated
congruence is the one defined by the seven gauge operations.

A \emph{contextual step} is a triple $(U,\rho,V)$ replacing the subword
$s(\rho)$ by $t(\rho)$ in a word $U\,s(\rho)\,V$.  In this notation
words are written in their traversal order, with $U$ a prefix and $V$
a suffix.  Empty subwords and empty contexts are permitted, and an
occurrence is specified by its context.  Let $\Gamma_{\mathcal R}(A,B)$
be the graph of words from $A$ to $B$ and contextual steps between them,
and let $\Pi\Gamma_{\mathcal R}(A,B)$ be its free path groupoid.

\begin{definition}\label{norm:peiffer-relation}
For two relation occurrences in successive subwords, the
\emph{Peiffer square} is
\begin{equation}\label{norm:eq-peiffer-square}
\begin{tikzcd}[column sep=large,row sep=large]
U\,s(\rho)\,V\,s(\sigma)\,W
 \arrow[r,"\rho"] \arrow[d,"\sigma"'] &
U\,t(\rho)\,V\,s(\sigma)\,W \arrow[d,"\sigma"]\\
U\,s(\rho)\,V\,t(\sigma)\,W \arrow[r,"\rho"'] &
U\,t(\rho)\,V\,t(\sigma)\,W.
\end{tikzcd}
\end{equation}
The edge labels abbreviate the indicated contextual occurrences.
Impose equality of its two length-two derivations, including the
versions using inverse generators and empty subwords.  Let
$\mathcal G_{\mathcal R}(A,B)$ be the quotient of
$\Pi\Gamma_{\mathcal R}(A,B)$ by the smallest family of groupoid
congruences containing these equalities and preserved by adding
composable prefixes and suffixes.
\end{definition}

\begin{theorem}[Free strict gauge presentation]
\label{norm:free-track-category}
There is a strict $(2,1)$-category $\mathbb M_{\mathcal R}$ whose objects
are $\Sigma_0$, whose $1$-cells are the words of $\mathsf W$, and whose
hom-groupoids are $\mathcal G_{\mathcal R}(A,B)$.  It has the following
universal property.  For a strict $2$-category $\mathbb D$, assigning
objects to $\Sigma_0$, $1$-cells to $\Sigma_1$, and an invertible
$2$-cell to each $\rho\in\mathcal R$ with the prescribed source and
target extends uniquely to a strict $2$-functor
\[
 \mathbb M_{\mathcal R}\longrightarrow\mathbb D.
\]
\end{theorem}

\begin{proof}
Adding a fixed prefix or suffix sends contextual steps to contextual
steps.  It therefore induces a functor of free path groupoids, and this
functor descends to their quotients because the defining congruences
are stable under contexts.  These are the two whiskering operations.

Let $\alpha:T\Rightarrow T'$ and $\beta:S\Rightarrow S'$ be
composable $2$-cells, where $T,T':A\to B$ and $S,S':B\to C$ are words.
Define their horizontal composite by first applying $\alpha$ in the
$T$-part and then applying $\beta$ in the $S$-part:
\begin{equation}\label{norm:eq-horizontal}
 \beta*\alpha
   =(\beta\mathbin{\triangleright}T')
       \circ(S\mathbin{\triangleleft}\alpha).
\end{equation}
Here $S\mathbin{\triangleleft}\alpha$ denotes left whiskering and
$\beta\mathbin{\triangleright}T'$ right whiskering; the symbol
$\circ$ in~\eqref{norm:eq-horizontal} is vertical composition.
Peiffer squares imply
\begin{equation}\label{norm:eq-interchange-elementary}
 (\beta\mathbin{\triangleright}T')
       \circ(S\mathbin{\triangleleft}\alpha)
 =
 (S'\mathbin{\triangleleft}\alpha)
       \circ(\beta\mathbin{\triangleright}T).
\end{equation}
For elementary steps this is one of
\eqref{norm:eq-peiffer-square}; for finite derivations it follows by
successively exchanging their elementary steps.  Formal inverses obey
the same equation because the hom-categories are groupoids.

Equation~\eqref{norm:eq-interchange-elementary}, together with
functoriality of whiskering, shows that
\eqref{norm:eq-horizontal} is a functor of the pair
$(\beta,\alpha)$.  Explicitly, in a composite of two such horizontal
pairs, the middle steps acting in the two different subwords can be
exchanged by~\eqref{norm:eq-interchange-elementary}; the steps in each
subword then compose vertically.  This is the interchange law.
Expanding the horizontal composite of three derivations performs the
first, second, and third derivations in that order in either
parenthesization.  Strict associativity of word concatenation makes
their contexts identical.  Empty words and empty derivations give the
strict unit laws.  Thus the claimed strict $2$-category exists, and
every $2$-cell is invertible.

For the universal property, extend the assignments on $\Sigma_1$ to
words by strict composition in $\mathbb D$.  Send a contextual
generator to the corresponding whiskering of its assigned $2$-cell,
and send a formal inverse to the inverse $2$-cell.  This first defines
functors from the free path groupoids.  Interchange in $\mathbb D$
makes every Peiffer square commute, so they factor through
$\mathcal G_{\mathcal R}(A,B)$.  Their construction respects both
compositions and all units, giving the required strict $2$-functor.
Every $1$-cell and $2$-cell is generated by the specified data, which
proves uniqueness.
\end{proof}

\begin{proposition}[Connected components of the presentation]
\label{norm:pi-zero-presentation}
Let $\equiv_{\mathcal R}$ be the smallest congruence on $\mathsf W$
containing the pairs $(s(\rho),t(\rho))$.  Then
\[
 \pi_0\mathbb M_{\mathcal R}
       \cong \mathsf W/\!\equiv_{\mathcal R}
\]
by an isomorphism identity on objects.  In particular, the cartesian
and square presentations have connected-component categories
$\mathsf{PM}_{\mathcal Q}$ and $\pi_0\mathsf{Ref}_{\mathcal Q}$,
respectively.  The full gauge presentation has the further quotient
described in Proposition~\ref{norm:full-gauge-further-quotient}.
\end{proposition}

\begin{proof}
Two words are in the same component of
$\Pi\Gamma_{\mathcal R}(A,B)$ exactly when they are connected by a
finite sequence of generating relations, their inverses, and their
instances in contexts.  This is precisely
$\equiv_{\mathcal R}$.  Taking the Peiffer quotient identifies parallel
derivations and does not change which pairs of objects admit a
derivation.  Therefore the components are unchanged.  Composition is
concatenation on both sides.  The two stated identifications now
follow from Theorem~\ref{norm:quotient-comparison}.
\end{proof}

\begin{proposition}[Coherence from the canonical normal form]
\label{norm:cartesian-coherence}
Let $\mathbb M_{\mathrm{cart}}$ be the cartesian presentation of
Theorem~\ref{norm:free-track-category}.  Write $n(T)$ for the fixed roof
word~\eqref{norm:eq-canonical-roof}, including its identity legs when
necessary, and choose a normalizing $2$-cell
\[
 r_T:T\Longrightarrow n(T),\qquad r_{n(T)}=\mathrm{id}_{n(T)}.
\]
Such choices exist by Theorem~\ref{norm:canonical-normal-form}.  For
each elementary contextual step $\alpha:T\Rightarrow T'$, impose the
relation between $2$-cells
\begin{equation}\label{norm:eq-normalization-coherence}
 r_T=r_{T'}\circ\alpha.
\end{equation}
This is an unrestricted, possibly infinite family indexed by all
elementary contextual steps.  It forms a homotopy basis for the
cartesian presentation:
in the resulting strict $(2,1)$-category, any two parallel $2$-cells are
equal.  The induced strict $2$-functor to the locally discrete
$2$-category $\mathsf{PM}_{\mathcal Q}$ is a biequivalence.
\end{proposition}

\begin{proof}
For a cartesian step, $\mathcal N(T)=\mathcal N(T')$ by
Theorem~\ref{norm:canonical-normal-form}; hence $n(T)=n(T')$ as the
chosen image-roof words.  Thus~\eqref{norm:eq-normalization-coherence}
compares parallel $2$-cells.  Equivalently,
one may adjoin a $3$-cell between its two sides and then identify
$2$-cells connected by these $3$-cells in arbitrary contexts.

In the quotient, every elementary contextual step satisfies
\[
 \alpha=r_{T'}^{-1}\circ r_T.
\]
The same formula holds for its inverse.  For a composite derivation
$\theta:T\Rightarrow T'$, the consecutive factors $r_U$ and $r_U^{-1}$
cancel, giving
\[
 \theta=r_{T'}^{-1}\circ r_T.
\]
Thus all parallel derivations are equal.  A derivation between two
words exists precisely when their partial-map interpretations agree,
by Theorem~\ref{norm:canonical-normal-form}.  It follows that the
quotient hom-groupoid has exactly one morphism between any two words
with the same interpretation and none between words with different
interpretations.  Its functor to the discrete set of partial maps is
therefore fully faithful and essentially surjective.  Interpretation
is identity on objects and compatible with both compositions, so these
local equivalences give the claimed biequivalence.
\end{proof}

\begin{example}\label{norm:why-peiffer}
The Peiffer relations are already necessary for two independent
composable reductions.  In the chain category $[4]$, take all arrows
as $\mathcal E$ and only identities as $\mathcal Q$.  Starting with the
word $0\to1\to2\to3\to4$, one may compose the first two arrows and
then the last two, or do these operations in the reverse order.  The
intermediate words are respectively
$0\to2\to3\to4$ and $0\to1\to2\to4$, and both derivations end at
$0\to2\to4$.  They are different reduced words in the free path
groupoid.  Their equality in $\mathcal G_{\mathcal R}(0,4)$ is exactly
the corresponding Peiffer square.
\end{example}

The cartesian and square presentations in
Theorem~\ref{norm:free-track-category} retain formal derivations and have
the connected-component categories described in
Theorem~\ref{norm:quotient-comparison}.
Proposition~\ref{norm:cartesian-coherence} identifies all parallel
cartesian derivations.  The full gauge quotient also erases
automorphisms at intermediate objects.
\section{Open interfaces and composition}\label{open:section}

We describe boundaries by leaves or by ports.  The leaf description admits
boundary-compatible path functors and determines the cartesian changes of
boundary.  The port description composes networks by joining interface wires
and removing the interface; it is used for the decorated networks below.

\subsection{Boundary leaves and cartesian change of boundary}

\begin{definition}\label{open:leaf-category}
A \emph{leaf-open causal-net} from a finite set $A$ to a finite set $B$ is a
causal-net $G$ with injections
\[
 i^-:A\hookrightarrow V(G),\qquad i^+:B\hookrightarrow V(G)
\]
having disjoint images.  Each $i^-(a)$ has indegree zero and outdegree one,
and each $i^+(b)$ has indegree one and outdegree zero.  A morphism
$(f,F,g):(G,i^-,i^+)\to(H,j^-,j^+)$ consists of functions $f:A\to A'$,
$g:B\to B'$ and a functor $F:\mathrm{P}(G)\to\mathrm{P}(H)$ such that
\[
 F_0i^-=j^-f,\qquad F_0i^+=j^+g.
\]
Write $\mathsf{OpCau}$ for the resulting category and
\[
 \partial:\mathsf{OpCau}\longrightarrow
 \mathsf{FinSet}\times\mathsf{FinSet}
\]
for its boundary functor.
\end{definition}

Composition in $\mathsf{OpCau}$ is componentwise.  The boundary equations are
preserved by composition, so this defines a category.  The assignment
$j(G)=(G,\varnothing,\varnothing)$ is fully faithful: a map between two such
objects is specified by its path functor alone.

Recall that $u:X\to Y$ over $a:\partial X\to\partial Y$ is cartesian if every
map $v:Z\to Y$ over $ab$ has a unique factorization $v=uw$ with
$\partial w=b$.

\begin{theorem}[Cartesian boundary maps]\label{open:cartesian}
A morphism $(f,F,g)$ of $\mathsf{OpCau}$ is $\partial$-cartesian if and only
if $F$ is an isomorphism in $\mathsf{Cau}$.  Its two boundary maps are then
injective.  Consequently $\partial$ is not a Grothendieck fibration over
$\mathsf{FinSet}^2$, whereas its restriction to boundary injections is a
split fibration over $\mathsf{FinInj}^2$.
\end{theorem}

\begin{proof}
Suppose $u=(f,F,g):G\to H$ is cartesian.  For every causal-net $K$, the
boundary of $j(K)$ is $(\varnothing,\varnothing)$.  The unique map from
this boundary to $\partial H$ factors uniquely through $\partial G$.
Cartesian lifting therefore gives a bijection
\[
 \operatorname{Hom}_{\mathsf{Cau}}(K,G)
 \xrightarrow{\ F\circ-\ }
 \operatorname{Hom}_{\mathsf{Cau}}(K,H).
\]
Taking $K=H$ supplies $R:H\to G$ with $FR=\mathrm{id}_H$; injectivity for
$K=G$ gives $RF=\mathrm{id}_G$.  Thus $F$ is an isomorphism.  Since $F_0i^-$
and $F_0i^+$ are injective, the boundary equations force $f$ and $g$ to be
injective.

Conversely, suppose $F$ is invertible.  Given $v=(a,V,b):L\to H$ and a
factorization of its boundary map through $(f,g)$, the only possible lift
has underlying functor $F^{-1}V$.  If the factorization is $(a,b)=(fh,gk)$,
then
\[
 F^{-1}_0V_0i_L^-=F^{-1}_0j^-fh=i_G^-h,
 \qquad
 F^{-1}_0V_0i_L^+=F^{-1}_0j^+gk=i_G^+k.
\]
This lift is an open morphism and is unique.

There are open nets with a one-element input boundary.  The map from a
two-element input set onto that boundary has no cartesian lift, by the
first assertion.  Hence $\partial$ is not a fibration over all finite-set
maps.  For injections $f:A\hookrightarrow A'$ and $g:B\hookrightarrow B'$
and an open net $(H,j^-,j^+)$ over $(A',B')$, choose the lift with the same
underlying net and boundary maps $j^-f,j^+g$.  Its underlying functor is
the identity.  These choices preserve identities and composition literally,
which gives the asserted splitting over $\mathsf{FinInj}^2$.
\end{proof}

\subsection{Acyclicity of a glued interface}

For interfaces with arbitrary vertices, gluing can create directed cycles.
The following criterion characterizes when the directed-graph pushout is
acyclic.

\begin{theorem}[Interface criterion]\label{open:interface-criterion}
Let $G,H$ be finite acyclic directed multigraphs and let
$i:B\hookrightarrow V(G)$ and $j:B\hookrightarrow V(H)$ be injections.
For $b,b'\in B$, set
\[
 bR_Gb'\ \Longleftrightarrow\
 \text{a nonempty directed path in $G$ joins $i(b)$ to $i(b')$},
\]
and define $R_H$ similarly.  The graph $G\cup_BH$, obtained by identifying
$i(b)$ with $j(b)$ for every $b$, is acyclic if and only if the relation
$R_G\cup R_H$ has no directed cycle.  Equivalently, there is a strict total
order on $B$ extending both interface reachability relations.
\end{theorem}

\begin{proof}
A directed cycle in the graph of $R_G\cup R_H$ determines nonempty paths
in $G$ or $H$ whose endpoints are successive interface vertices.  Their
concatenation is a nonempty closed directed walk in $G\cup_BH$, and a
finite graph containing such a walk contains a directed cycle.

Conversely, a directed cycle in $G\cup_BH$ cannot be contained entirely in
one of the original graphs.  Record its successive visits to the interface
and subdivide it further whenever the graph supplying its edges changes.
After segments of length zero are omitted, each segment is a nonempty
path in $G$ or $H$ between interface vertices.  Thus the cycle gives a
nonempty closed walk in $R_G\cup R_H$, which contains a cycle.  Finally,
a finite relation is acyclic precisely when its transitive closure admits
a linear extension.
\end{proof}

\begin{corollary}\label{open:source-sink-gluing}
Identifying output leaves of a leaf-open causal-net with input leaves of
another preserves acyclicity.
\end{corollary}

\begin{proof}
There is no nonempty path between two output leaves in the first graph,
or between two input leaves in the second.  Both interface relations in
Theorem~\ref{open:interface-criterion} are empty.
\end{proof}

The graph pushout retains a bivalent vertex at each joined pair of leaves.
For example, gluing two single-edge nets produces a two-edge path.  To obtain
identity wires, we use the following port description and remove the
interface during composition.  Such descriptions of open graphs and their
composition are part of the graphical treatment of monoidal categories
\cite{JoyalStreet1991,DixonKissinger2013}; structured and decorated cospans
provide complementary general constructions
\cite{BaezCourser2020,BaezCourserVasilakopoulou2022}.

\subsection{Port networks and wire splicing}

\begin{definition}\label{open:port-net}
An \emph{acyclic port network} $G:A\to B$ consists of a finite set $V(G)$
of events, finite disjoint sets $I_G(v),O_G(v)$ of input and output flags
for each event, and a bijection
\begin{equation}\label{open:matching}
 w_G:A\sqcup O_G\xrightarrow{\ \cong\ }B\sqcup I_G,
 \qquad
 I_G=\coprod_{v\in V(G)}I_G(v),\quad
 O_G=\coprod_{v\in V(G)}O_G(v).
\end{equation}
All coproducts are tagged.  A \emph{wire} is a pair $(s,w_G(s))$; their set
is denoted $E(G)$.  The directed multigraph on $V(G)$ with an edge $v\to u$
for each wire from $O_G(v)$ to $I_G(u)$ is required to be acyclic.
A wire from $A$ to $B$ is called a \emph{through-wire}.

An isomorphism of port networks is a bijection of events and of their flags
preserving input and output flags and the matching.  For networks with the
same boundary, it is required to be the identity on $A$ and $B$.
\end{definition}

Attaching a separate source vertex to each input and a separate sink vertex
to each output converts a port network into a leaf-open causal-net.
Removing those boundary vertices gives the inverse construction, up to
boundary-preserving isomorphism.  An event of valence $(1,1)$ remains an event;
only the designated interface is removed by the following operation.

\begin{definition}\label{open:splicing}
For $G:A\to B$ and $H:B\to C$, define $H\circ_B G:A\to C$ to have events
$V(G)\sqcup V(H)$, retaining all their flags.  Its matching is
\begin{equation}\label{open:splicing-formula}
 w_{H\circ_B G}(s)=
 \begin{cases}
 w_G(s),&s\in A\sqcup O_G,\ w_G(s)\in I_G,\\
 w_H(b),&s\in A\sqcup O_G,\ w_G(s)=b\in B,\\
 w_H(s),&s\in O_H.
 \end{cases}
\end{equation}
In particular, the two wires incident with each $b\in B$ become one wire.
The \emph{identity network} $1_A:A\to A$ has no events and matching
$\mathrm{id}_A$.
\end{definition}

\begin{theorem}[Composition of port networks]\label{open:monoidal-category}
Finite sets and boundary-preserving isomorphism classes of acyclic port
networks form a symmetric monoidal category
$\mathsf{Net}_{\mathrm{ac}}$.  Composition is wire splicing, identities are
$1_A$, and tensor product is disjoint union.  The groupoids of actual port
networks and their boundary-preserving isomorphisms form the hom-groupoids
of a bicategory with the same composition and canonical associators and
unitors.
\end{theorem}

\begin{proof}
First, \eqref{open:splicing-formula} is a bijection from
$A\sqcup O_G\sqcup O_H$ to $C\sqcup I_G\sqcup I_H$.  A target in $I_G$
has its unique preimage under $w_G$.  A target in $C\sqcup I_H$ has a
unique preimage under $w_H$; if that preimage is $b\in B$, replace it by
the unique preimage of $b$ under $w_G$.  This describes the inverse
matching.  The new event graph contains edges within $G$, within $H$, and
from an event of $G$ to an event of $H$.  There are no edges in the reverse
direction.  Concatenating topological orders of the two event graphs
therefore gives a topological order of the composite.

For three composable networks, a composite wire is obtained by following
the unique matching at every interface until an event input or an external
output is reached.  This description is independent of the order in which
the two interfaces are removed.  Both parenthesizations have the same
events and flags, up to the canonical reassociation of tagged unions, and
the same wire matching under this reassociation.  Thus composition is
associative on isomorphism classes.  Following a matching through $1_A$
changes no wire, so $1_A$ is a two-sided identity.  Isomorphisms preserve
this construction and splice to isomorphisms of composites.

Disjoint union preserves acyclicity.  Splicing a disjoint union performs
the two splicings separately, which proves the interchange equation for
tensor product and composition.  The empty set and the empty network
give the tensor units.  Associativity, unit, and symmetry maps are the
event-free networks corresponding to the canonical bijections of finite
sets.  Their coherence equations hold because they are the corresponding
equations for these bijections.

At the level of actual networks, the reassociations just described give
the bicategorical associators and unitors.  Every composite in the
pentagon identifies an event or flag with the same tagged original event
or flag and follows the same wire through the interfaces.  Hence the
pentagon commutes.  The same argument with an event-free identity network
proves the triangle.
\end{proof}

The category
$\mathsf{OpCau}$ allows boundary-compatible path functors.  The hom-groupoids
in Theorem~\ref{open:monoidal-category} use boundary-preserving network
isomorphisms.  Wire splicing and the descent theorem below are defined on
the latter groupoids.
\section{Gauge groupoids and descent}\label{gau:section}

Let $\mathcal S$ be a small symmetric monoidal category and let
$\mathcal S^{\simeq}$ denote its subgroupoid of objects and isomorphisms.
Diagrams on a fixed network form a groupoid whose morphisms are compatible
families of edge isomorphisms.  We use the gauge relation of Lu and Tang
\cite[Definition~4]{LuTang2022} and retain these isomorphisms as morphisms.
Proposition~\ref{gau:structural-example} distinguishes this relation from
the symmetry-generated relation in \cite[Section~1.2]{Lu2023}.

\subsection{Diagram groupoids and monoidal equivalence}

Choose linear orders on the input and output flags at each event of a port
network $G:A\to B$.  We call this choice a polarization.  Fix a bracketing
of each ordered tensor product, and use the monoidal unit for an empty
product.  For a flag $h$, the notation $X_h$ means the label of its unique
incident wire.

\begin{definition}\label{gau:diagram-groupoid}
An $\mathcal S$-diagram on $G$ consists of an object $X_e$ of $\mathcal S$
for every wire $e$ and a morphism
\[
 d_v:\bigotimes_{h\in I_G(v)}X_h
       \longrightarrow\bigotimes_{k\in O_G(v)}X_k
 \qquad(v\in V(G)).
\]
A gauge transformation $(X,d)\to(X',d')$ is a family of isomorphisms
$\gamma_e:X_e\to X'_e$ satisfying
\begin{equation}\label{gau:vertex-equation}
 \left(\bigotimes_{k\in O_G(v)}\gamma_k\right)d_v
 =d'_v\left(\bigotimes_{h\in I_G(v)}\gamma_h\right)
 \qquad(v\in V(G)).
\end{equation}
These transformations compose componentwise; their inverses are the
componentwise inverses.  The resulting groupoid is denoted
$\mathcal D_{\mathcal S}(G)$.
\end{definition}

Boundary wires are included in the family $\gamma$.  The resulting boundary
isomorphisms allow the output labels of one diagram to be matched with the
input labels of another.

\begin{lemma}[Polarization independence]\label{gau:polarization}
For two polarizations $P,P'$ of $G$, canonical reordering isomorphisms
define an isomorphism of the corresponding diagram groupoids.  These
isomorphisms preserve all wire labels and satisfy
$R_{P',P''}R_{P,P'}=R_{P,P''}$ and $R_{P,P}=\mathrm{id}$.
\end{lemma}

\begin{proof}
Let $r^{\mathrm{in}}_v$ and $r^{\mathrm{out}}_v$ be the symmetry and
associativity isomorphisms from the tensors ordered by $P$ to those ordered
by $P'$.  Replace $d_v$ by
\[
 r^{\mathrm{out}}_v d_v(r^{\mathrm{in}}_v)^{-1}
\]
and retain each $X_e$ and $\gamma_e$.  Naturality of the symmetry and
associativity maps carries \eqref{gau:vertex-equation} to the corresponding
equation for $P'$.  The coherence theorem for symmetric monoidal
categories identifies successive reorderings with the reordering of the
composite permutation \cite{JoyalStreet1991}.  It gives the two asserted
identities and makes $R_{P',P}$ the inverse.
\end{proof}

Consequently a network isomorphism induces an isomorphism of diagram
groupoids by relabelling flags, followed, when needed, by the canonical
change of polarization.  These maps respect composition.  In statements
about splicing, the polarization at an event is the one inherited from the
factor containing that event.

\begin{theorem}[Invariance under monoidal equivalence]\label{gau:equivalence}
A strong symmetric monoidal functor $F:\mathcal S\to\mathcal T$ induces a
functor
\[
 F_G:\mathcal D_{\mathcal S}(G)\longrightarrow
       \mathcal D_{\mathcal T}(G).
\]
If the underlying functor $F$ is an equivalence, then $F_G$ is an
equivalence for every finite port network $G$.  It is compatible with the
boundary functors induced by $F:\mathcal S^{\simeq}\to\mathcal T^{\simeq}$.
\end{theorem}

\begin{proof}
Write
\[
 \mu_{(X_i)}:\bigotimes_iF(X_i)\xrightarrow{\cong}
 F\!\left(\bigotimes_iX_i\right)
\]
for the iterated tensorator, including the unit comparison when the index
set is empty.  The induced diagram has labels $F(X_e)$ and vertex maps
\[
 \mu_{O_G(v)}^{-1}F(d_v)\mu_{I_G(v)}.
\]
On gauges it applies $F$ to every edge isomorphism.  Naturality of the
tensorator proves \eqref{gau:vertex-equation} for the images and establishes
functoriality.

Suppose $F$ is fully faithful.  A gauge between two image diagrams has a
unique preimage on each wire, since the map on hom-sets is bijective.
These preimages are isomorphisms: their inverses are the preimages of the
inverse gauges.  Faithfulness, together with naturality of $\mu$, shows
that they satisfy the vertex equations.  Hence $F_G$ is fully faithful.

Suppose also that $F$ is essentially surjective, and let $(Y,a)$ be a
$\mathcal T$-diagram.  Choose $X_e\in\mathcal S$ and isomorphisms
$z_e:F(X_e)\to Y_e$.  Transport each $a_v$ along the tensors of the $z_e$
and along $\mu$ to obtain a morphism
\[
 F\!\left(\bigotimes_{I_G(v)}X_h\right)
 \longrightarrow
 F\!\left(\bigotimes_{O_G(v)}X_k\right).
\]
Fullness gives a preimage $d_v$.  The family $(z_e)$ is a gauge from
$F_G(X,d)$ to $(Y,a)$.  This proves essential surjectivity.  The assertion
about boundaries follows directly from the labels on their incident
wires.
\end{proof}

The theorem justifies computations in a strict symmetric monoidal model
of $\mathcal S$.  The boundary and descent constructions remain equivalent
under that replacement.

\begin{proposition}[Symmetry-generated gauges]\label{gau:structural-example}
The quotient of diagrams by gauges generated only by symmetry
isomorphisms need not be invariant under strict symmetric monoidal
equivalence.
\end{proposition}

\begin{proof}
Let $\mathbf 1$ be the terminal strict symmetric monoidal category.  Let
$\mathcal T$ have objects $\mathbb N$, exactly one morphism between any
two objects, tensor product given by addition, and unit $0$.  It is a
strict symmetric monoidal groupoid, and the projection
$\mathcal T\to\mathbf1$ is a strict symmetric monoidal equivalence.
Every symmetry in $\mathcal T$ is the identity of the object $m+n=n+m$.
Thus any composite of symmetries preserves each edge label.

Take the closed network with one wire from a source event to a sink
event.  For each $n\in\mathbb N$, there is a unique diagram with that wire
label: its event maps are the unique arrows $0\to n$ and $n\to0$.
Symmetry-generated gauge identifies none of the distinct labels.  Its
quotient is therefore $\mathbb N$, whereas the corresponding quotient for
$\mathbf1$ is a singleton.  With all edge isomorphisms admitted, the
diagram groupoids in this example are equivalent, as
Theorem~\ref{gau:equivalence} asserts.
\end{proof}

\begin{remark}\label{gau:free-path-groupoid}
A graph of generating gauge steps determines a free path groupoid, but
its loops also record the chosen presentation.  For example, let
$\mathcal S=\mathbf1$ and let three source events feed one sink event.
The six polarizations at the sink are connected by unique reordering maps,
so their reordering groupoid is thin.  In the free path groupoid generated
by these maps, a triangle through three distinct polarizations is a
nontrivial reduced loop.  Symmetric monoidal coherence identifies this
composite with the identity.  Definition~\ref{gau:diagram-groupoid}
imposes these relations by composing edge isomorphisms in $\mathcal S$.
\end{remark}

\subsection{A description by group actions}

Choose one object $X_c$ in every isomorphism class
$c\in\pi_0(\mathcal S^{\simeq})$.  For a tuple
$\boldsymbol c=(c_e)_{e\in E(G)}$, put
\begin{align}
 T_G(\boldsymbol c)
 &=\prod_{v\in V(G)}
   \operatorname{Hom}_{\mathcal S}
   \left(\bigotimes_{h\in I_G(v)}X_{c_h},
         \bigotimes_{k\in O_G(v)}X_{c_k}\right),
       \label{gau:tensor-set}\\
 K_G(\boldsymbol c)
 &=\prod_{e\in E(G)}\operatorname{Aut}_{\mathcal S}(X_{c_e}).
       \label{gau:gauge-group}
\end{align}
The group in \eqref{gau:gauge-group} acts on \eqref{gau:tensor-set} by
\begin{equation}\label{gau:action}
 (\gamma\cdot d)_v
 =\left(\bigotimes_{k\in O_G(v)}\gamma_k\right)d_v
  \left(\bigotimes_{h\in I_G(v)}\gamma_h\right)^{-1}.
\end{equation}
For a group $K$ acting on a set $T$, the notation $T/\!/K$ denotes the
action groupoid, whose arrows $t\to t'$ are the elements $k$ with $kt=t'$.

\begin{proposition}[Gauge decomposition]\label{gau:action-decomposition}
There is an equivalence
\begin{equation}\label{gau:action-equivalence}
 \mathcal D_{\mathcal S}(G)
 \simeq
 \coprod_{\boldsymbol c\in\pi_0(\mathcal S^{\simeq})^{E(G)}}
 T_G(\boldsymbol c)/\!/K_G(\boldsymbol c).
\end{equation}
In particular, the automorphism group of a diagram is the stabilizer
specified by \eqref{gau:vertex-equation} with $d'=d$.
\end{proposition}

\begin{proof}
The full subgroupoid consisting of diagrams whose wire labels are the
chosen representatives is essentially surjective: choose an isomorphism
on every wire and transport the event maps by \eqref{gau:action}.  Two
objects of this subgroupoid have isomorphic edge labels only when their
tuples $\boldsymbol c$ coincide.  For a fixed tuple, the objects are
$T_G(\boldsymbol c)$ and the arrows are precisely the elements of
$K_G(\boldsymbol c)$ satisfying the action equation.  This proves
\eqref{gau:action-equivalence} and the stabilizer assertion.
\end{proof}

\subsection{Boundary groupoids and cutting}

For a finite set $A$, define
\[
 \mathcal B_{\mathcal S}(A)=(\mathcal S^{\simeq})^A.
\]
Restriction to incident wire labels gives functors
\begin{equation}\label{gau:boundary-span}
 \mathcal B_{\mathcal S}(A)
 \xleftarrow{\ s_G\ }\mathcal D_{\mathcal S}(G)
 \xrightarrow{\ t_G\ }\mathcal B_{\mathcal S}(B).
\end{equation}
On arrows they restrict the family of edge isomorphisms.

For functors $p:\mathcal X\to\mathcal Z$ and
$q:\mathcal Y\to\mathcal Z$ between groupoids, their \emph{homotopy
pullback} $\mathcal X\times^h_{\mathcal Z}\mathcal Y$ is the groupoid of
triples $(x,y,\alpha)$ with an isomorphism $\alpha:p(x)\to q(y)$.
A morphism $(x,y,\alpha)\to(x',y',\alpha')$ is a pair $(u,v)$ satisfying
\begin{equation}\label{gau:iso-comma-equation}
 \alpha' p(u)=q(v)\alpha.
\end{equation}
This is the weak pullback used to compose spans of groupoids
\cite{BaezHoffnungWalker2010}.

\begin{theorem}[Descent across an interface]\label{gau:descent}
For acyclic port networks $G:A\to B$ and $H:B\to C$, cutting every wire
at the removed interface defines an equivalence
\begin{equation}\label{gau:descent-equivalence}
 \operatorname{Cut}_{G,H}:
 \mathcal D_{\mathcal S}(H\circ_B G)
 \xrightarrow{\ \simeq\ }
 \mathcal D_{\mathcal S}(G)
 \times^h_{\mathcal B_{\mathcal S}(B)}
 \mathcal D_{\mathcal S}(H),
\end{equation}
where the two functors into the base are $t_G$ and $s_H$.
The cutting functor preserves the two external boundary functors
strictly.  It has a quasi-inverse which preserves the input boundary
strictly and the output boundary by a specified natural isomorphism.
The statement includes networks with through-wires.
\end{theorem}

\begin{proof}
Write $K=H\circ_B G$ and $\mathcal P$ for the groupoid on the right of
\eqref{gau:descent-equivalence}.  Each original wire of $G$ or $H$ lies in
a unique wire of $K$.  Given a diagram on $K$, give every original wire
that wire's label and retain all event maps.  At an interface $b$, the
two labels agree, so choose the identity as the comparison isomorphism.
This defines $\operatorname{Cut}_{G,H}$ on objects.  On gauges it copies
the isomorphism of a spliced wire to both of its pieces.  The resulting
pair satisfies \eqref{gau:iso-comma-equation}.

For two diagrams on $K$, a morphism between their cuts is a pair of gauges
whose two components agree at every interface wire, because both
comparison isomorphisms are identities.  The pair therefore gives one
isomorphism on each wire of $K$.  Its vertex equations are exactly the
vertex equations in the two factors.  This establishes a bijection on
every hom-set, so cutting is fully faithful.

For essential surjectivity, take $(D,E,\alpha)\in\mathcal P$.  Write
\[
 \alpha_b:X_b\xrightarrow{\cong}Y_b
\]
for the comparison from the output label of $D$ at $b$ to the input
label of $E$ at $b$.  Form a diagram $E^{\alpha}$ on $H$ by replacing the
label $Y_b$ of every wire beginning at $b$ with $X_b$.  Let
$r_e:E^{\alpha}_e\to E_e$ be $\alpha_b$ on such a wire and the identity
on every other wire.  Each wire has only one source, so these assignments
are unambiguous.  Define its event maps by transport,
\begin{equation}\label{gau:transport}
 d^{\alpha}_v=
 \left(\bigotimes_{k\in O_H(v)}r_k\right)^{-1}
 d^E_v
 \left(\bigotimes_{h\in I_H(v)}r_h\right).
\end{equation}
Thus $r:E^{\alpha}\to E$ is a gauge.  Every altered wire starts at a
boundary input and hence is not an output flag of any event.  The left
factor in~\eqref{gau:transport} is therefore the identity.

The diagrams $D$ and $E^{\alpha}$ now have equal labels at the interface.
Join their incident wires and retain their event maps to obtain a diagram
$L(D,E,\alpha)$ on $K$.  Its cut is
$(D,E^{\alpha},\mathrm{id})$, and
\[
 (\mathrm{id}_D,r):
 \operatorname{Cut}_{G,H}L(D,E,\alpha)
 \longrightarrow(D,E,\alpha)
\]
is an isomorphism in $\mathcal P$.  Indeed, its interface equation is
$\alpha_b= r_b$.

For a morphism $(\gamma,\delta)$ in $\mathcal P$, define $L(\gamma,\delta)$
using $\gamma$ on every wire contributed by $G$, including spliced wires,
and $\delta$ on the remaining wires of $H$.  The equation
$\alpha'_b\gamma_b=\delta_b\alpha_b$ ensures the vertex equations after
the transport \eqref{gau:transport}.  It also proves that the displayed
isomorphisms form a natural transformation
$\operatorname{Cut}_{G,H}L\Rightarrow\mathrm{id}_{\mathcal P}$.
The definitions give $L\operatorname{Cut}_{G,H}=\mathrm{id}$ under the
canonical identification of wires.  Thus $L$ is a quasi-inverse.

The input boundary of $L(D,E,\alpha)$ is that of $D$.  At an output
$c\in C$, the label remains that of $E$ unless the incident wire of $H$
is a through-wire beginning at some $b$.  In the latter case the new
label is $X_b$, and $\alpha_b:X_b\to Y_b$ supplies the comparison with
the original output.  These comparisons are the image of $r$ under
$t_H$ and are natural in $(D,E,\alpha)$.  Hence they give the specified
natural isomorphism of output boundary functors.  Cutting itself copies
labels at the external endpoints and preserves both boundary functors
strictly, including on through-wires.
\end{proof}

\subsection{Spans and boundary framings}

We write $\mathsf{HSpan}(\mathsf{Grpd})$ for the category whose objects are
small groupoids and whose arrows are equivalence classes of spans of
groupoids.  Here an equivalence of spans is an equivalence of their
middle groupoids together with specified natural isomorphisms commuting
with the two legs; the equivalence relation is generated by such maps.
Composition is homotopy pullback, and tensor product is cartesian product.
These operations are well defined on equivalence classes.  In fact,
equivalences induce equivalences on the explicit groupoids
\eqref{gau:iso-comma-equation}; iterated homotopy pullbacks have the same
description by tuples and successive comparison isomorphisms.  This
also gives associativity.  The identity span of $\mathcal X$ has middle
groupoid $\mathcal X$ and both legs the identity, and the corresponding
unit laws follow by forgetting an isomorphic copy of an object.

\begin{corollary}[Compositional gauge semantics]\label{gau:span-semantics}
The assignments
\[
 A\longmapsto\mathcal B_{\mathcal S}(A),\qquad
 G\longmapsto
 [\mathcal B_{\mathcal S}(A)\xleftarrow{s_G}
 \mathcal D_{\mathcal S}(G)\xrightarrow{t_G}\mathcal B_{\mathcal S}(B)]
\]
define a symmetric monoidal functor
\[
 \mathsf{Net}_{\mathrm{ac}}
 \longrightarrow\mathsf{HSpan}(\mathsf{Grpd}).
\]
The cutting equivalences are natural under boundary-preserving network
isomorphisms and satisfy the associativity and unit coherence equations
before passage to equivalence classes of spans.
\end{corollary}

\begin{proof}
Relabelling by a network isomorphism gives an isomorphism of diagram
groupoids preserving boundary labels, so the span depends only on the
network's isomorphism class.  Theorem~\ref{gau:descent} identifies its
composition with homotopy-pullback composition.  There is a canonical
isomorphism
\[
 \mathcal D_{\mathcal S}(1_A)\cong\mathcal B_{\mathcal S}(A)
\]
under which both boundary maps are the identity: the identity network
has precisely one through-wire for each $a$ and no event maps.  This
proves preservation of identities.

A diagram, or a gauge, on a disjoint union is exactly a pair of diagrams,
or gauges, on its two components.  Therefore
\[
 \mathcal D_{\mathcal S}(G\sqcup H)
 \cong\mathcal D_{\mathcal S}(G)\times\mathcal D_{\mathcal S}(H),
 \qquad
 \mathcal B_{\mathcal S}(A\sqcup C)
 \cong\mathcal B_{\mathcal S}(A)\times\mathcal B_{\mathcal S}(C).
\]
The empty network gives the terminal groupoid.  These isomorphisms commute
with the two boundary maps and with permutations of components, proving
the symmetric monoidal assertion.

For a chain of three networks, either iterated cutting functor assigns
the same labels to every wire piece, the same event maps, and identity
comparisons at both interfaces.  After the canonical reassociation of
the homotopy pullback, the two functors agree.  The argument with four
networks proves the pentagon, and cutting an identity network proves the
triangle.  Relabelling events and flags commutes with restriction and
duplication of labels, giving naturality under network isomorphisms.
\end{proof}

For prescribed boundary objects
$\lambda^-\in\mathcal B_{\mathcal S}(A)$ and
$\lambda^+\in\mathcal B_{\mathcal S}(B)$, define the groupoid of
\emph{framed diagrams} by the homotopy fiber
\begin{equation}\label{gau:framed-fibre}
 \mathcal D_{\mathcal S}(G;\lambda^-,\lambda^+)
 :=\operatorname{hofib}_{(\lambda^-,\lambda^+)}(s_G,t_G).
\end{equation}
An object consists of $D$ and isomorphisms
$\theta^-:s_GD\to\lambda^-$,
$\theta^+:t_GD\to\lambda^+$.  An arrow $\gamma:D\to D'$ preserves these
framings when
$\theta'^{-}s_G\gamma=\theta^-$ and
$\theta'^{+}t_G\gamma=\theta^+$.  These are explicit boundary data; the
isomorphisms allow a through-wire to carry a transport between differently
presented boundary objects.

\begin{proposition}\label{gau:framed-descent}
The equivalence of Theorem~\ref{gau:descent} induces an equivalence on
homotopy fibers over any prescribed external boundary objects.  For the
identity network one has an equivalence with a discrete groupoid,
\begin{equation}\label{gau:identity-framed}
 \mathcal D_{\mathcal S}(1_A;\lambda,\mu)
 \simeq
 \operatorname{Iso}_{\mathcal B_{\mathcal S}(A)}(\lambda,\mu)_{\mathrm{disc}}.
\end{equation}
\end{proposition}

\begin{proof}
An equivalence of groupoids commuting with maps to a base induces an
equivalence of their homotopy fibers.  This follows either from
\eqref{gau:iso-comma-equation}, or by transporting the fiber's specified
isomorphism along the unit and counit of a quasi-inverse.  Cutting
commutes strictly with both external boundary functors, so this
observation applies to \eqref{gau:descent-equivalence}.

For $1_A$, an object of the fiber is a triple $(X,\theta^-,\theta^+)$
with $\theta^-:X\to\lambda$ and $\theta^+:X\to\mu$.  Send it to
$\theta^+(\theta^-)^{-1}$.  Between two such triples there is a unique
framing-preserving arrow precisely when these isomorphisms agree.  Every
isomorphism $u:\lambda\to\mu$ is represented by
$(\lambda,\mathrm{id}_{\lambda},u)$.  This proves
\eqref{gau:identity-framed}.
\end{proof}

\begin{example}\label{gau:pi0-obstruction}
Let $K$ be a nontrivial group and let $BK$ be its one-object groupoid.
The homotopy pullback of the two unique functors $*\to BK$ is the
discrete groupoid with object set $K$.  Consequently
\[
 \pi_0(*\times^h_{BK}*)\cong K,
 \qquad
 \pi_0(*)\times_{\pi_0(BK)}\pi_0(*)\cong\{*\}.
\]
Thus connected components alone do not preserve interface composition.
The comparison isomorphisms in Theorem~\ref{gau:descent} retain the
information lost by replacing every boundary groupoid with its set of
components.
\end{example}
\subsection{Event contraction and descent}
\label{eval:subsection}

Contracting a block of events replaces its diagram by the corresponding
composite morphism.  The contractions considered here preserve all external
ports and retain each wire between distinct blocks.  We show that they
commute with interface descent when each block lies within one piece.

\begin{definition}\label{eval:admissible}
An \emph{admissible event partition} of a port network $G:A\to B$ is a
partition $\mathcal W$ of $V(G)$ into nonempty blocks such that the following
quotient is acyclic.  For each $W\in\mathcal W$, replace its events by one
event, delete the wires whose two incident events belong to $W$, and retain
all other wires.  The input and output flags of the new event are the
original flags incident with the retained wires.  The matching and boundary
ports are inherited from $G$.  Denote the resulting network by
$G/\mathcal W$ and the contraction by $q:G\to G/\mathcal W$.
The empty event set has its unique empty partition.
\end{definition}

Admissibility is determined by acyclicity of the quotient event graph and
can be tested by a topological sort.  Distinct retained wires remain
distinct.  On the associated leaf-open
causal-nets, $q$ is a coarse-graining: internal edges are contracted and all
other edges are preserved individually.

\begin{lemma}\label{eval:convex-blocks}
Each block of an admissible event partition is path-convex in the event
graph.  A partition into path-convex blocks need not be admissible.
\end{lemma}

\begin{proof}
If a directed path leaves a block and subsequently returns to it, its image
in the quotient contains a nonempty closed directed walk.  This contradicts
admissibility.  All edges of the induced subgraph on a block are included,
so this is exactly path-convexity.

For the converse assertion, take four events $x_0,x_1,y_0,y_1$ and the four
edges
\[
 x_0\longrightarrow x_1,\qquad y_0\longrightarrow y_1,\qquad
 x_0\longrightarrow y_1,\qquad y_0\longrightarrow x_1.
\]
There are no paths of length two.  The two blocks
$\{x_0,x_1\}$ and $\{y_0,y_1\}$ are connected and path-convex, whereas
their quotient has an edge in each direction between its two events.
\end{proof}

Fix a symmetric monoidal category $\mathcal S$.  We write tensor products
in a fixed parenthesization and order the incident flags at every event.
Symmetry and associativity isomorphisms give the required reordering maps.
Different choices are related by the polarization isomorphisms of
Lemma~\ref{gau:polarization}.

\begin{lemma}[Evaluation on an acyclic block]\label{eval:block-evaluation}
An $\mathcal S$-decoration $D$ of an acyclic port network with ordered input
and output ports determines a morphism
\[
 \operatorname{ev}(D):\bigotimes_{a\in A}X_a
       \longrightarrow\bigotimes_{b\in B}X_b.
\]
It is independent of the order in which available events are evaluated.
If $\gamma:D\to D'$ is an edge gauge, then
\begin{equation}\label{eval:naturality}
 \left(\bigotimes_{b\in B}\gamma_b\right)\operatorname{ev}(D)
   =\operatorname{ev}(D')
       \left(\bigotimes_{a\in A}\gamma_a\right).
\end{equation}
Replacing disjoint admissible blocks by their evaluations preserves the
evaluation of the whole network.
\end{lemma}

\begin{proof}
Choose a topological order of the event graph.  Initially the active wires
are the input wires.  At each event, move its incoming active wires to the
front in their flag order, preserving the relative order of all other
active wires.  Apply its vertex morphism tensored with identities on those
other wires, and replace the input prefix by its ordered output wires.
At the end, reorder the active wires into the prescribed output
order.  A through-wire remains active throughout and carries an identity.
Events with no inputs or no outputs are treated using the monoidal unit.

Two topological orders are related by interchanges of adjacent incomparable
events: move the first event of one order to the beginning of the other,
passing only events incomparable to it, and continue inductively.  For each
such interchange, the two event maps act on disjoint active factors.
Bifunctoriality of tensor product and naturality of the symmetry identify
the two resulting maps.  The associativity and symmetry coherence equations
identify their reorderings.  Thus all topological orders give the same
morphism, as in the graphical calculus of
\cite{JoyalStreet1991}.

To prove~\eqref{eval:naturality}, insert the gauge equation at each event
in a topological evaluation.  On an internal wire, the outgoing gauge from
one event is the incoming gauge at the next event and cancels after solving
the adjacent vertex equations.  Equivalently, induction on the active
frontier carries its tensor product of gauge maps from the initial frontier
to the final one.  This gives precisely~\eqref{eval:naturality}, including
through-wires.

For an admissible partition, first choose a topological order of the
quotient and then a topological order within each block.  Their concatenation
is a topological order of the original event graph.  Evaluating in this
order evaluates the blocks consecutively.  The preceding independence
therefore identifies blockwise and global evaluation.
\end{proof}

\begin{theorem}[Contraction functor]\label{eval:contraction-functor}
An admissible event contraction $q:G\to G/\mathcal W$ induces a functor
\[
 q_*:\mathcal D_{\mathcal S}(G)\longrightarrow
          \mathcal D_{\mathcal S}(G/\mathcal W).
\]
It preserves boundary labels and their gauge maps.  On objects it retains
the labels on surviving wires and decorates each quotient event by the
evaluation of its block.  On morphisms it retains the gauge isomorphisms
on surviving wires.  Nested admissible contractions $q$ and $r$ give an
admissible composite partition.  Under the canonical network isomorphism
between the iterated and direct quotient, there is a natural isomorphism
\begin{equation}\label{eval:composition}
 r_*q_*\ \cong\ (rq)_*.
\end{equation}
These comparisons satisfy the associativity and unit coherence equations.
The construction also commutes with disjoint unions and with strong
symmetric monoidal equivalences of coefficient categories, up to their
canonical natural isomorphisms.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{eval:block-evaluation} to the network induced by each
block, with every wire crossing its boundary treated as an external wire.
Equation~\eqref{eval:naturality} is exactly the vertex gauge equation in
the quotient.  Thus the proposed maps define gauge morphisms.  Identities
and composites are preserved because their surviving edge components are
preserved.  Boundary wires survive individually, proving the assertion
about the boundary functors.

For nested partitions, the evaluation at an event of the final quotient is
the evaluation of the same original diagram on both sides of
\eqref{eval:composition}.  The final assertion of
Lemma~\ref{eval:block-evaluation} identifies the vertex maps.  Their
surviving wire labels agree.  After the canonical polarization transports,
identity maps on these labels give~\eqref{eval:composition}.  For three
nested partitions, all composites of these comparisons identify the same
original evaluation and the same surviving wire components.  Hence the
associativity diagram commutes.  Singleton partitions give the unit
equations.

Disjoint union evaluates by tensor product.  A strong symmetric monoidal
functor carries every local tensor, composition, unit, and symmetry in the
evaluation to the corresponding expression through its structural
isomorphisms.  Induction over the topological evaluation gives the asserted
natural comparison.  The structural coherence equations make these
comparisons compatible with nested partitions.
\end{proof}

An admissible contraction usually changes the decoration groupoid.  For
example, contracting the two events of a closed state--costate network
replaces $(u,\varphi)$ by the scalar $\varphi(u)$.  The distinct gauge
orbits with scalar zero in Proposition~\ref{ex:state-costate} all map to
the same scalar decoration.

\begin{theorem}[Contraction and interface descent]\label{eval:descent}
Let $G:A\to B$ and $H:B\to C$ be port networks with admissible event
contractions $q_G$ and $q_H$.  The union of their event partitions is an
admissible contraction $q$ of $H\circ_B G$, and there is a canonical
network isomorphism
\[
 (H\circ_B G)/q\ \cong\ (H/q_H)\circ_B(G/q_G).
\]
Under this isomorphism, the descent equivalences fit into a naturally
commutative square.  Write
$\mathcal P(G,H)=\mathcal D_{\mathcal S}(G)
\times^h_{\mathcal B_{\mathcal S}(B)}\mathcal D_{\mathcal S}(H)$; then
\begin{equation}\label{eval:descent-square}
\begin{tikzcd}[column sep=large]
 \mathcal D_{\mathcal S}(H\circ_B G)
   \arrow[r,"\operatorname{Cut}","\simeq"'] \arrow[d,"q_*"'] &
 \mathcal P(G,H)
   \arrow[d,"(q_G)_*\times^h(q_H)_*"] \\
 \mathcal D_{\mathcal S}((H/q_H)\circ_B(G/q_G))
   \arrow[r,"\operatorname{Cut}","\simeq"'] &
 \mathcal P(G/q_G,H/q_H).
\end{tikzcd}
\end{equation}
The comparison is coherent under iterated splicing and nested contractions.
\end{theorem}

\begin{proof}
Every new event edge created by splicing points from a $G$-event to an
$H$-event.  Consequently, concatenating topological orders of $G/q_G$ and
$H/q_H$ proves admissibility of the union partition.  Deleting wires
internal to a block and splicing wires at $B$ concern disjoint incidences;
each original surviving wire follows the same route under either order of
operations.  This gives the stated network isomorphism.

The right-hand functor in~\eqref{eval:descent-square} exists because the
contractions preserve both boundary functors.  Cutting a decoration of the
composite gives the same label on the two halves of each interface wire,
with identity interface isomorphism.  Evaluation of a block uses exactly
the same vertex maps and internal wires before and after this cut, since
the block lies in one piece.  Thus the square commutes after the canonical
polarization identifications.  For a general object of the homotopy
pullback, interface isomorphisms transport the incident block input labels.
Equation~\eqref{eval:naturality} identifies this transport with transport
after evaluating the block.  This proves naturality for the explicit
gluing quasi-inverse as well.  Through-wires are retained unchanged by
these contractions, so the output boundary comparisons carried by their
interface isomorphisms are retained as well.

For several interfaces and nested contractions, every comparison retains
the same external edge gauges and evaluates the same original diagram.
The coherence of Theorem~\ref{eval:contraction-functor} and of successive
cuts in Theorem~\ref{gau:descent} therefore proves the final assertion.
\end{proof}
\section{Computations and examples}\label{ex:section}

For essentially finite groupoids, descent gives a weighted sum over
interface labels.  Finite-field vector spaces yield explicit formulas for
these weights, and a state--costate network illustrates how contraction
changes gauge orbits and stabilizers.  A separate family of discrete
networks gives refinement spaces with nontrivial higher homotopy.

\subsection{Groupoid cardinality and the interface measure}

A groupoid $\mathcal X$ is \emph{essentially finite} if it has finitely
many isomorphism classes of objects and every automorphism group is finite.
Its cardinality is
\begin{equation}\label{ex:cardinality}
 |\mathcal X|=\sum_{[x]\in\pi_0\mathcal X}
                     \frac{1}{|\operatorname{Aut}_{\mathcal X}(x)|}.
\end{equation}
It is invariant under equivalence.  Products multiply cardinalities and
disjoint unions add them.  For a finite group $K$ acting on a finite set
$T$, the orbit--stabilizer formula gives
\begin{equation}\label{ex:action-cardinality}
 |T\mathbin{//}K|=\frac{|T|}{|K|}.
\end{equation}
The resulting calculus of spans is a form of groupoidification
\cite{BaezHoffnungWalker2010}.

\begin{proposition}[Finite homotopy integration]\label{ex:fubini}
Let $\mathcal X\xrightarrow{f}\mathcal B\xleftarrow{g}\mathcal Y$ be
functors between essentially finite groupoids.  Write $\mathcal X_b$ and
$\mathcal Y_b$ for their homotopy fibers at $b$.  Then
\begin{align}
 |\mathcal X|&=
 \sum_{[b]\in\pi_0\mathcal B}
       \frac{|\mathcal X_b|}{|\operatorname{Aut}_{\mathcal B}(b)|},
       \label{ex:fubini-one}\\
 |\mathcal X\times^h_{\mathcal B}\mathcal Y|
   &=\sum_{[b]\in\pi_0\mathcal B}
       \frac{|\mathcal X_b|\,|\mathcal Y_b|}
            {|\operatorname{Aut}_{\mathcal B}(b)|}.
       \label{ex:fubini-two}
\end{align}
\end{proposition}

\begin{proof}
Choose one representative $x$ for every isomorphism class in $\mathcal X$.
For a fixed $b$, its contribution to the homotopy fiber is the action
groupoid of $\operatorname{Aut}_{\mathcal X}(x)$ on
$\operatorname{Iso}_{\mathcal B}(f(x),b)$, with action induced by $f$.
This set is empty unless $f(x)\cong b$; otherwise its size is
$|\operatorname{Aut}_{\mathcal B}(b)|$.  Equation
\eqref{ex:action-cardinality} therefore gives
\[
 |\mathcal X_b|=
 |\operatorname{Aut}_{\mathcal B}(b)|
 \sum_{[x]:\,f(x)\cong b}
       \frac{1}{|\operatorname{Aut}_{\mathcal X}(x)|}.
\]
Summing proves~\eqref{ex:fubini-one}.  The homotopy fiber over $b$ of the
projection $\mathcal X\times^h_{\mathcal B}\mathcal Y\to\mathcal B$
is equivalent to $\mathcal X_b\times\mathcal Y_b$.  Indeed, isomorphisms
$f(x)\to b$ and $g(y)\to b$ determine the interface isomorphism
$f(x)\to g(y)$ by composition, and conversely.  Apply the first formula
and multiplicativity to obtain~\eqref{ex:fubini-two}.
\end{proof}

For boundary labels $\lambda$ on $A$ and $\mu$ on $B$, put
\[
 K_G(\lambda,\mu)
   =|\mathcal D_{\mathcal S}(G;\lambda,\mu)|.
\]
Assume that these homotopy fibers and the interface sum below are finite.
In the vector-space examples, one may restrict to finitely many
wire-dimension assignments, provided the restrictions on the pieces and
their composite correspond under cutting and gluing.  The framed descent
theorem and Proposition~\ref{ex:fubini} give
\begin{equation}\label{ex:kernel-composition}
 K_{H\circ_B G}(\lambda,\mu)
  =\sum_{[\nu]\in\pi_0\mathcal B_{\mathcal S}(B)}
       \frac{K_G(\lambda,\nu)K_H(\nu,\mu)}
            {|\operatorname{Aut}_{\mathcal B_{\mathcal S}(B)}(\nu)|}.
\end{equation}
The unit has kernel
\begin{equation}\label{ex:unit-kernel}
 K_{1_A}(\lambda,\mu)=
 \begin{cases}
 |\operatorname{Aut}(\lambda)|,&\lambda\cong\mu,\\
 0,&\lambda\not\cong\mu.
 \end{cases}
\end{equation}
This follows from the discrete isomorphism groupoid in
\eqref{gau:identity-framed} and is the identity for the weighted
composition~\eqref{ex:kernel-composition}.

For a nontrivial finite group $K$, the homotopy pullback in
Example~\ref{gau:pi0-obstruction} has cardinality $|K|$.  Its set-theoretic
counterpart after passage to components has one element.  Passing to
connected components therefore changes the interface weight.

\subsection{Finite-field tensor networks}

Let $q$ be a prime power and take $\mathcal S$ to be a small skeleton of
the symmetric monoidal category of finite-dimensional $\Fq$-vector spaces.
Fix a nonnegative dimension $d_e$ for every wire $e$ of $G$.  For an event
$v$, define
\[
 d_{\mathrm{in}}(v)=\prod_{e\in I_G(v)}d_e,\qquad
 d_{\mathrm{out}}(v)=\prod_{e\in O_G(v)}d_e,\qquad
 N(G,\mathbf d)=\sum_{v\in V(G)}
                 d_{\mathrm{in}}(v)d_{\mathrm{out}}(v),
\]
where a flag indexes its incident wire and an empty product is $1$.
Write $\mathcal D_{\mathbf d}(G)$ for the corresponding dimension
component of the decoration groupoid.

\begin{proposition}\label{ex:finite-field-cardinality}
For fixed $\mathbf d$, the groupoid $\mathcal D_{\mathbf d}(G)$ is
essentially finite and
\begin{equation}\label{ex:finite-field-full}
 |\mathcal D_{\mathbf d}(G)|
 =\frac{q^{N(G,\mathbf d)}}
         {\displaystyle\prod_{e\in E(G)}|\GL_{d_e}(\Fq)|},
 \qquad
 |\GL_d(\Fq)|=\prod_{j=0}^{d-1}(q^d-q^j).
\end{equation}
The value for $d=0$ is $1$.  Let $E_{\mathrm{int}}$ consist of wires
joining two events and let $E_{\mathrm{th}}$ consist of through-wires.
If boundary labels $\lambda,\mu$ have the prescribed incident dimensions,
then the framed homotopy fiber has cardinality
\begin{equation}\label{ex:finite-field-framed}
 |\mathcal D_{\mathbf d}(G;\lambda,\mu)|
 =q^{N(G,\mathbf d)}
   \frac{\displaystyle\prod_{e\in E_{\mathrm{th}}}|\GL_{d_e}(\Fq)|}
        {\displaystyle\prod_{e\in E_{\mathrm{int}}}|\GL_{d_e}(\Fq)|}.
\end{equation}
It is empty if a boundary dimension does not match its incident wire.
\end{proposition}

\begin{proof}
Choose $V_e=\Fq^{d_e}$.  A vertex decoration is an arbitrary linear map
from a space of dimension $d_{\mathrm{in}}(v)$ to one of dimension
$d_{\mathrm{out}}(v)$.  The product $T$ of all these spaces of maps has
$q^{N(G,\mathbf d)}$ elements.  The gauge group is
$K=\prod_e\GL(V_e)$, acting by output changes of basis and inverse input
changes of basis.  Proposition~\ref{gau:action-decomposition} identifies
the decoration component with $T\mathbin{//}K$, so
\eqref{ex:action-cardinality} proves~\eqref{ex:finite-field-full}.
The displayed order of $\GL_d$ counts its ordered bases: the next column
must avoid the span of the preceding columns.

The prescribed boundary component is a one-object groupoid with
automorphism group
\[
 K_{\partial}=\prod_{a\in A}\GL(V_a)\times
                         \prod_{b\in B}\GL(V_b).
\]
By~\eqref{ex:fubini-one}, its homotopy fiber has cardinality
$|T\mathbin{//}K|\,|K_{\partial}|$.  A wire with exactly one boundary
endpoint contributes one group factor to both numerator and denominator,
so these factors cancel.  A through-wire contributes two factors to
$K_{\partial}$ and one to $K$, leaving one numerator factor.  An internal
wire contributes only its denominator factor.  This gives
\eqref{ex:finite-field-framed}, without requiring a free gauge action.
\end{proof}

For a network without through-wires,
\eqref{ex:finite-field-framed} divides only by the internal changes of
basis.  For an identity network it gives the number of boundary
isomorphisms, as required by~\eqref{ex:unit-kernel}.  These are two cases
of the same homotopy-fiber calculation.

\subsection{A state--costate network and its stabilizers}

Let $G:\varnothing\to\{b\}$ consist of one event with one outgoing wire,
and let $H:\{b\}\to\varnothing$ consist of one event with one incoming
wire.  At a fixed space $V=\Fq^d$, their decorations are a vector $u\in V$
and a covector $\varphi\in V^*$.  Descent becomes the equivalence
\begin{equation}\label{ex:state-costate-descent}
 [V\mathbin{//}\GL(V)]\times^h_{B\GL(V)}
 [V^*\mathbin{//}\GL(V)]
 \simeq [(V\times V^*)\mathbin{//}\GL(V)],
\end{equation}
where $g$ acts on a pair by $(gu,\varphi g^{-1})$.

\begin{proposition}\label{ex:state-costate}
For $d\geq2$, the groupoid on the right of
\eqref{ex:state-costate-descent} has $q+3$ isomorphism classes.  Their
stabilizers are as follows, with one class for each listed value of
$a\in\Fq^\times$:
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Condition & Representative & Stabilizer order\\
\midrule
$u=0,\ \varphi=0$ & $(0,0)$ & $|\GL_d(\Fq)|$\\
$u\ne0,\ \varphi=0$ & $(e_1,0)$ & $q^{d-1}|\GL_{d-1}(\Fq)|$\\
$u=0,\ \varphi\ne0$ & $(0,e_1^*)$ & $q^{d-1}|\GL_{d-1}(\Fq)|$\\
$u,\varphi\ne0,\ \varphi(u)=0$ & $(e_1,e_2^*)$ & $q^{2d-3}|\GL_{d-2}(\Fq)|$\\
$\varphi(u)=a\ne0$ & $(e_1,a e_1^*)$ & $|\GL_{d-1}(\Fq)|$\\
\bottomrule
\end{tabular}
\end{center}
For $d=1$, the fourth row is absent and there are $q+2$ classes.  For
$d=0$ there is one class.  In every dimension,
\begin{equation}\label{ex:state-costate-mass}
 \left|[(V\times V^*)\mathbin{//}\GL(V)]\right|
     =\frac{q^{2d}}{|\GL_d(\Fq)|}.
\end{equation}
\end{proposition}

\begin{proof}
The vanishing of $u$, the vanishing of $\varphi$, and the scalar
$a=\varphi(u)$ are gauge invariants.  Each displayed case is a single
orbit.  For the two one-sided cases, extend the nonzero vector to a basis
or use the dual argument.  If $a\ne0$, decompose
$V=\langle u\rangle\oplus\ker\varphi$ to obtain the stated normal form.
If both entries are nonzero and $a=0$, extend $u$ to a basis of
$\ker\varphi$ and choose a vector sent to $1$ by $\varphi$, giving
$(e_1,e_2^*)$ after reordering.  These cases exhaust all pairs.

The stabilizer of $(e_1,0)$ fixes the first column and has order
$q^{d-1}|\GL_{d-1}|$; the covector case is dual.  For
$(e_1,a e_1^*)$ with $a\ne0$, both the first column and first row are
fixed, so the remaining block is an arbitrary element of $\GL_{d-1}$.
For $(e_1,e_2^*)$, the first column is $e_1$ and the second row is $e_2^*$.
In the ordered decomposition with first two coordinates distinguished,
the stabilizer matrices have the form
\[
 \begin{pmatrix}
 1&\alpha&r\\
 0&1&0\\
 0&c&M
 \end{pmatrix},
 \qquad M\in\GL_{d-2}(\Fq).
\]
There are $1+(d-2)+(d-2)=2d-3$ free scalar entries outside $M$, giving
the stabilizer order in the fourth row.  The lower-dimensional cases follow directly.  Finally,
the whole decoration set has $q^{2d}$ elements, so
\eqref{ex:action-cardinality} proves~\eqref{ex:state-costate-mass}.
\end{proof}

For $d\geq2$, the stabilizer calculation gives the explicit identity
\begin{equation}\label{ex:mass-identity}
 \frac{1}{|\GL_d|}
 +\frac{2}{q^{d-1}|\GL_{d-1}|}
 +\frac{1}{q^{2d-3}|\GL_{d-2}|}
 +\frac{q-1}{|\GL_{d-1}|}
 =\frac{q^{2d}}{|\GL_d|}.
\end{equation}
Here every general linear group is over $\Fq$.  The two framed pieces in
\eqref{ex:state-costate-descent} have cardinality $q^d$, and the interface
has automorphism group $\GL_d$.  Thus the same value follows directly
from the descent sum.

\noindent\begin{minipage}{\linewidth}
Some exact values are
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$q$ & $d$ & Number of gauge classes & Groupoid cardinality\\
\midrule
2&1&4&$4$\\
2&2&5&$8/3$\\
2&3&5&$8/21$\\
3&1&5&$9/2$\\
3&2&6&$27/16$\\
\bottomrule
\end{tabular}
\end{center}
\end{minipage}

Contracting the two events evaluates the scalar $a=\varphi(u)$.
For $d\geq1$, the cardinality of the fiber at $a$ is
\begin{equation}\label{ex:scalar-fibers}
 W_d(a)=
 \begin{cases}
 \displaystyle\frac{q^d+(q^d-1)q^{d-1}}{|\GL_d(\Fq)|},&a=0,\\[7pt]
 \displaystyle\frac{1}{|\GL_{d-1}(\Fq)|},&a\ne0.
 \end{cases}
\end{equation}
Indeed, $u=0$ permits every covector when $a=0$, and each $u\ne0$
admits $q^{d-1}$ covectors with any specified value on $u$.  The target
scalar groupoid is discrete, so these are also the homotopy-fiber weights
of the contraction functor.  Their sum is~\eqref{ex:state-costate-mass}.

\subsection{Spherical refinement spaces}

Consider discrete causal-nets $A=\{0,1\}$ and $B=[n]=\{1,\ldots,n\}$
with $n\geq2$.
A roof $A\leftarrow D\hookrightarrow B$ with a surjective left map is
specified, after identifying $D$ with its image, by two disjoint nonempty
subsets $S_0,S_1\subseteq[n]$.  Its left map sends $S_i$ to $i$.
Refinement is inclusion of both subsets.  Let $\mathcal R_n$ be this
finite poset.  It is the roof-refinement poset for these endpoints in
either the coarse-graining or the fusion calculus.

\begin{proposition}\label{ex:refinement-sphere}
The nerve of $\mathcal R_n$ has geometric realization homeomorphic to
$S^{n-2}$.  More precisely, $\mathcal R_n$ is the poset of nonempty proper
faces of the polytope
\begin{equation}\label{ex:root-polytope}
 P_n=\operatorname{conv}\{e_i-e_j:i,j\in[n],\ i\ne j\}
       \ \subset\ \left\{z\in\mathbb R^n:\sum_i z_i=0\right\}.
\end{equation}
\end{proposition}

\begin{proof}
For disjoint nonempty $S,T$, define
\[
 F_{S,T}=\operatorname{conv}\{e_i-e_j:i\in S,\ j\in T\}
         =\Delta_S-\Delta_T.
\]
It is exposed by the linear functional taking coefficient $1$ on $S$,
$-1$ on $T$, and $0$ elsewhere.  Since the supports are disjoint,
$F_{S,T}$ is affinely a product of simplices of dimension
$|S|+|T|-2$.

Conversely, any nonzero linear functional on the hyperplane containing
$P_n$ is represented by coefficients $c_i$ that are not all equal.
Its maximum on the roots is $\max_i c_i-\min_j c_j$.  The maximizing roots
are exactly $e_i-e_j$ with $i$ in the nonempty maximum set $S$ and $j$
in the disjoint nonempty minimum set $T$.  Thus every proper nonempty
face is $F_{S,T}$.  The vertices of this face determine $S,T$, and
$F_{S,T}\subseteq F_{S',T'}$ holds precisely when
$S\subseteq S'$ and $T\subseteq T'$.  This proves the poset assertion.

The polytope has dimension $n-1$ and contains the origin in its relative
interior: its roots span the displayed hyperplane and occur in opposite
pairs.  Radial projection therefore identifies its boundary with
$S^{n-2}$.  The nerve of its nonempty proper face poset is the barycentric
subdivision of that boundary, proving the result.
\end{proof}

This polyhedral complex is the familiar graph-homomorphism complex
$\operatorname{Hom}(K_2,K_n)$, expressed here through roof refinements
\cite[Proposition~4.3]{BabsonKozlov2006}.  For $n=3$, the nerve has twelve vertices and
twelve edges and is a circle.  For $n=4$, it has face numbers
$(50,144,96)$ and is a triangulated $2$-sphere.  In particular, its
fundamental groupoid is equivalent to a point while its second homotopy
group is $\mathbb Z$.  Passing from this refinement category to its
groupoid completion therefore loses higher homotopy.  The space belongs
to the explicit refinement calculus; additional gauge relations must be
analyzed before comparing it with a larger minor quotient.

\subsection{Finite verification}

We also checked the examples by exact finite enumeration.  Take the source
with edges $0\to1$, $1\to2$, and $0\to2$, and the target with two parallel
edges $i\to j$ for each $0\leq i<j\leq2$.  Enumeration gives
115 functors and all 13,225 ordered functor pairs.  All 11 pairs with more
than one natural transformation satisfy the complete factorization of
Theorem~\ref{cmp:factorization}.  Direct enumeration also agrees with
39,675 rooted boundary decisions and 13,645 root-path transport tests.
An independent minor calculation examines 10,482 fusion--embedding
corners in the 76 simple acyclic graphs on at most four vertices with
fixed topological vertex order, allowing multigraph fusion targets.
The pushout criterion agrees with exhaustive enumeration of fusion
extensions in every case; all 1,885 path-convex corners admit a right
filling.  Further calculations enumerate invertible matrices, gauge orbits,
and stabilizers for the cases in the preceding table, and compute the nerve
homology of $\mathcal R_n$ for $2\leq n\leq4$ over $\mathbb F_2$.
These finite calculations check the examples independently of the proofs,
which apply to the full parameter ranges stated above.
\section{Further questions}\label{sec:further}

The results leave questions about comparison targets, classes of embeddings,
refinement topology, and the extension of diagram semantics to more general
causal maps.

\subsection{Comparison classification beyond free targets}

Theorem~\ref{cmp:evaluation} characterizes the targets for
which one component determines a comparison.  The stronger factorization
of Theorem~\ref{cmp:factorization} uses freeness, and
Example~\ref{cmp:product-counterexample} shows how commuting relations can
support ambiguity along a nontrivial loop.  It remains to characterize
finite cancellative acyclic categories $D$ such that every set
$\operatorname{Nat}(F,F')$ containing at least two elements, with weakly
connected source, factors
through two constant functors.  Thin targets satisfy this property
vacuously.  Such a classification would identify which relations
between parallel composites introduce new kinds of ambiguity and whether
finitely many source categories suffice to test the property.

\subsection{Embedding classes and effective gauge invariants}

Theorem~\ref{min:right-filling-criterion} decides each fusion corner by a
finite acyclicity test.  Path-convexity supplies a composition-closed
class for which every such test succeeds.  A further problem is to
characterize larger classes of embeddings whose left and right fillings
remain in the class.  The dependence on both ambient reachability and
the identifications made by a fusion suggests a relative formulation
for families of allowed fusions.

The support invariant of Theorem~\ref{min:nonexact-fusion} is finite and
survives the full gauge congruence.  For larger endpoints, one can seek
invariants that combine terminal edge supports with the identifications
at successive edge-count levels.  A complete invariant, or an effective
decision procedure under fixed size bounds, would sharpen the
comparison between cartesian normalization, refinement, and
automorphism erasure.

\subsection{Higher refinement topology and finite presentations}

The hom-posets of $\mathsf{Ref}_{\mathcal Q}$ have monotone composition.
Taking their nerves therefore gives a simplicial enrichment, since the
nerve preserves products.  Proposition~\ref{ex:refinement-sphere} shows
that its mapping spaces can carry nonzero homotopy groups in arbitrarily
high degrees.  A localization comparison should describe how these spaces change
when the additional gauge relations are imposed, including how deletion
of intermediate automorphisms acts on refinement data.

The normalization relations of Proposition~\ref{norm:cartesian-coherence}
give an explicit, possibly infinite family.  One can seek a finite or
locally finite coherent presentation by finding a smaller family that
generates the critical-branching coherences.  Which bounded graph classes
admit such a presentation, and can the associated rewriting procedure
compute the higher homotopy of their refinement spaces?

\subsection{Semantic extension along more general causal maps}

Admissible event contractions evaluate an existing diagram and preserve
each external wire separately.  More general fusions identify wires
whose labels may be unrelated objects of the coefficient category.
Extending the semantic assignment to such maps requires additional
operations on labels and compatible rules for event morphisms.  The
problem is to identify the algebraic data that make these operations
functorial and satisfy a base-change law extending
Theorem~\ref{eval:descent}.

The present construction uses diagram groupoids and homotopy pullbacks.
A semantic theory
retaining noninvertible transformations or higher refinement data should
replace them with suitable categories or spaces and specify the
corresponding descent condition.  The boundary transport and unit
calculations in Sections~\ref{gau:section} and~\ref{ex:section} provide
the boundary and unit conditions that such an extension must preserve.

\end{document}